%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{cite}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\usepackage{embedfile}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\spanof}{\operatorname{span}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\one}{\mathbf 1}

\title{\vspace{-16pt}On the latent-noise proof of the\\Unique Games Conjecture}
\author{Stuart Hadfield\thanks{This note was generated with OpenAI ChatGPT through highly interactive, author-directed review of the cited proofs. AI-assisted checks are not independent peer review or formal verification.}\\[2pt]\small USRA Research Institute for Advanced Computer Science\\[2pt]
\small\href{mailto:shadfield@usra.edu}{\texttt{shadfield@usra.edu}}}
\date{21 December 2026}
\hypersetup{pdftitle={On the latent-noise proof of the Unique Games Conjecture},
 pdfauthor={Stuart Hadfield},
 pdfsubject={Detection thresholds and local decoding}}
\begin{document}
\embedfile[filespec=OpenAI-Apache-2.0.txt,mimetype=text/plain]{source/THIRD_PARTY_LICENSE_OpenAI.txt}
\embedfile[filespec=Research-Note-NOTICE.txt,mimetype=text/plain]{source/NOTICE.txt}
\nocite{openai,r17}
\maketitle
\begin{abstract}
This note explains and simplifies OpenAI's latent-noise proof of the Unique Games Conjecture. The conjecture asserts that it is NP-hard to distinguish instances where almost all constraints can be satisfied from those where even the best labeling satisfies only a small fraction. The proof uses specially constructed noise that rarely changes the intended label but can be detected by sufficiently many parity checks that are independent on the label space. We simplify the decoding argument by making explicit what each decoder can infer from its own message. Building on a subsequent analysis of the detection threshold in an independent note (Remark R17), we strengthen the detection guarantee from a constant probability to one arbitrarily close to unity. Together, these steps let us avoid repeating the final game. For completeness $1-\varepsilon$ and soundness $\delta$, the resulting simple unweighted bipartite games use $O(\varepsilon^{-6}\log^2(1/\delta))$ bits per label. The proof is self-contained apart from explicitly stated results from the literature.
\end{abstract}

\section*{Overview}
The Unique Games Conjecture connects hardness of approximation across
many optimization problems~\cite{khotsurvey,raghavendra}.
\nocite{kkmo,openai-release,community-ugc,khot,moshkovitz,fortnow-claude,elboim,dkkms,ks,kmsadvice,bks,hastad,ekl,kms,ds,bgs,moo,gw}
For MaxCut, it yields a sharp approximation barrier.
The Goemans--Williamson algorithm~\cite{gw} achieves an expected approximation
ratio $\alpha_{\mathrm{GW}}\simeq 0.878567$ in polynomial time. The conjecture implies that
improving on this ratio by any fixed positive amount is NP-hard~\cite{kkmo}.
More generally, Raghavendra~\cite{raghavendra} showed that under the conjecture,
semidefinite programming determines the approximation
threshold for every finite-domain constraint satisfaction problem.

At the heart of these results is a simple labeling problem. In Unique Games,
each vertex of a graph receives a label, and each edge specifies a one-to-one
correspondence between its endpoints' labels. The theorem explained here~\cite{openai}
establishes that it is NP-hard to distinguish instances where almost all
constraints can be satisfied from those where even the best labeling satisfies
only a tiny fraction. The label set depends on the desired error levels but
remains fixed as the graph grows.

The proof relies on specially constructed noise that rarely changes the
intended nonlinear label, yet can be detected by a sufficiently rich family
of linear parity checks. Each check reports whether a chosen set of bits
contains an even or odd number of ones and detects noise when this answer
changes. If a strategy passes the test often enough, one can recover consistent
answers to an underlying system of parity equations. The key question is how
reliable the checks must be for this recovery~to~succeed.

\newpage
\paragraph{Status (21 December 2026).}
This is an unrefereed exposition with proof variants. OpenAI describes
its released manuscripts as ``raw research data''~\cite{openai-release}.
The community record~\cite{community-ugc} reports that Comparator
accepted the Lean proof of the Unique Games gap reduction on
26 October 2026. The record updated on 21 December reports that the correspondence between the formal statement and the paper remains unaudited.
The formal proof does not cover
this note's variants, including its use of Ellis--Kindler--Lifshitz in
place of the source's Khot--Minzer--Safra input.

\section{Purpose and proof plan}\label{sec:introduction}
A Unique Games constraint specifies a bijection between the labels at its
two endpoints. A labeling satisfies it when the endpoint labels agree under
that bijection. The value of an unweighted instance is the maximum fraction
of constraints satisfied. The Unique Games Conjecture asks for
NP-hardness of distinguishing value at least $1-\varepsilon$ from value
at most $\delta$, for every fixed positive pair of errors, with an alphabet
chosen afterward \cite{khot}.

\begin{samepage}
\begin{theorem}[Unique Games theorem of OpenAI, with a label length bound]
\label{full:main}
For every fixed $0<\varepsilon,\delta<1/2$, there is a positive integer
$\ell$ and a deterministic polynomial-time reduction from $\mathrm{3SAT}$
to explicit unweighted simple bipartite Unique Games instances on
$K_{\mathrm{out}}=\F^\ell$ such that
\[
\begin{aligned}
 \varphi\text{ satisfiable}&\Longrightarrow
       \operatorname{val}(G_\varphi)\ge1-\varepsilon,\\
 \varphi\text{ unsatisfiable}&\Longrightarrow
       \operatorname{val}(G_\varphi)\le\delta.
\end{aligned}
\]
Every constraint is a translation
$a(v)=a(u)+c$ on $K_{\mathrm{out}}$.
The alphabet, polynomial degree and running-time constants depend only on
the prescribed errors. In the construction here we may take
$\ell=O(\varepsilon^{-6}\log^2(1/\delta))$.
\end{theorem}
\end{samepage}

Here $\ell$ counts bits per label, so the alphabet has $2^\ell$
elements. The estimate is specific to this construction. The proof
uses three results stated in Section~\ref{sec:standard-inputs},
none of which assumes Unique Games hardness. Corollary~\ref{mc:optimal} gives the classical MaxCut consequence.

\paragraph{What this note adds.}
We follow the argument from OpenAI's noise test to the
final Unique Games instance~\cite{openai}. Building on Remark R17~\cite{r17}, we strengthen the detection guarantee
from a constant probability to one arbitrarily close to unity.
We simplify the decoding argument by making explicit what each endpoint
can recover from its own message. Together, these refinements let us
derive an explicit label length bound from the desired soundness without
repeating the final game. We still use parallel repetition
for the underlying parity questions. Appendix~\ref{app:comparison}
compares our analysis with the original proof and version 1.0 of this note.

\paragraph{The central difficulty.}
The noise must satisfy two competing requirements.
It must rarely change the intended label, yet be reliably detected by sufficiently
many linear observations that are independent on the label space.
To see the difficulty, consider the ordinary rank-one test. For a binary matrix
$M$ with $\ell$ rows, this test compares $M$ with $M+al^\top$ for independent
uniform $a,l$. An evaluation $M\mapsto Mz$, $z\ne0$, is unchanged with
probability $(1+2^{-\ell})/2$, giving completeness close to one half.
OpenAI's latent gadget instead supplies a nonlinear evaluation that rarely
changes under additive noise, while linear measurements that distinguish
enough output directions detect the same noise with probability close to one.
The exact restriction-rank condition is stated in
Theorem~\ref{thm:quantitative-latent}.

The verifier tests affine tables on tuples of parity equations. Tables
with the same canonical key share a vertex label. Adding back a removed
translation turns equality of table responses into a Unique Games constraint.

\paragraph{Detection and decoding.}
Let $p$ bound the probability that noise changes the intended nonlinear label.
For a desired soundness $\delta$, choose a rational target $0<\delta_0\le\delta$.
We reserve half of this target for the intermediate game and the other half
for removing weights. Two questions drive the soundness analysis.

\paragraph{How much noise can linear observations miss?}
We require a miss probability of at most $\delta_0/4$. A one-step bound on rank loss along a random path to a noisy leaf gives a sufficient rank of order $p^{-3}\log(1/\delta_0)$. The estimate also holds for one fixed orientation per field line (Appendix~\ref{app:rank}).

Moshkovitz~\cite{moshkovitz} describes the construction as a rounded Hadamard code with a noise test.
For a generic space of folded rank $r$, her Lemma~7.2(2) bounds the probability of losing one rank by $O(r/|F|^2)$ over a field $F$ and rules out larger losses.\nocite{fortnow-claude}
Elboim~\cite{elboim} chooses the output dimension divisible by three to avoid
enlargement. Remark R17~\cite{r17} handles the remaining dimensions by padding. R17 gives a sufficient rank
$\lceil1.5p^{-3}\rceil+1$ at detection $1/8$ for sufficiently large
output dimensions, and the necessary bound $1/(4p)$ for a guarantee
uniform in the output dimension.

\paragraph{What information do the decoders need?}
With miss probability at most $\delta_0/4$, acceptance of at least $\delta_0/2$ forces Fourier mass
on low ranks. Elboim~\cite{elboim} gives a direct covering argument and a private
Fourier decoder related to our transfer and decoding steps.
We apply the Ellis--Kindler--Lifshitz fourth-moment bound directly to the
classes left uncovered by Elboim's argument. This gives slices on which one
output occurs frequently. Covering turns these slices into useful advice. With probability at least $\delta_0/8$, a sampled table lies in a useful row fiber
(Lemma~\ref{snd:cover}). We bound the total number of row and column conditions together. Each decoder uses only its own message. One chooses an answer list.
The other independently samples a Fourier frequency from its own table,
giving a fixed positive probability of agreement. The projected column constraints enter the agreement proof without being sent to the other decoder (Lemmas~\ref{snd:transfer}
and~\ref{snd:fourier-decode}).

The covering and advice arguments build on
Dinur--Khot--Kindler--Minzer--Safra \cite{dkkms}, Khot--Safra \cite{ks},
and Khot--Minzer--Safra \cite{kmsadvice}. Constant-output extraction is
already present in Barak--Kothari--Steurer \cite{bks}.

\paragraph{Completing the reduction.}
Projection replaces a small fraction of equations by variable questions.
Among them, a growing number have zero advice slope. On these \emph{clean}
coordinates, each side can reconstruct its message from its own questions,
and the question pairs have the ordinary equation--variable product law.
Parallel repetition makes agreement tend to zero, contradicting the
decoding lower bound. It remains to convert the resulting weighted game into a simple unweighted bipartite game. Conditional on the perturbation and a coset,
the two tested tables are independent and identically distributed.
This gives a bipartite game of the same value. Disjoint graphs between
copies of its vertices remove weights and parallel constraints.

\paragraph{Guide to the proof.}
Sections~2--3 introduce notation and inputs. Sections~4--5 describe the latent gadget and verifier.
Sections~6--7 prove soundness via local decoding and clean coordinates.
Section~8 completes the unweighted reduction and Section~9 derives the MaxCut consequence.
Section~10 discusses open questions and finite checks.
Appendices~A--B give the latent construction and rank analysis.
Appendix~C details parameters and encoding, Appendix~D proves the MaxCut composition,
and Appendix~E compares our analysis with OpenAI's and version~1.0.

Numbering in citations to OpenAI follows the original 58-page manuscript~\cite{openai}
(release commit and checksum in the bibliography). An earlier AI-generated account
for Lance Fortnow~\cite{fortnow-claude} gives an overview and detailed gadget calculations.

\section{Conventions and elementary identities}\label{sec:preliminaries}

All vector spaces are finite and binary unless a larger field is specified.
Write $\Hom(E_1,E_2)$ for the linear maps from $E_1$ to $E_2$, and
$E^*$ for the linear functionals from $E$ to $\F$.
Uniform sampling from a vector space includes zero. Samples are independent
unless a dependence is stated. Constraint occurrences retain separate
identifiers, even when they have the same endpoints and permutation.
An intermediate weighted game has positive rational occurrence weights
summing to one. Its value is the maximum total satisfied weight.
Rational numerators and denominators are encoded in binary.

\begin{center}
\small
\begin{tabular}{@{}lp{0.68\linewidth}@{}}
\hline
Notation & Meaning in the reduction\\
\hline
$\varepsilon,\delta$ & Target completeness loss and soundness.\\
$\varepsilon_0,\delta_0$ & Rational lower approximations to these targets.\\
$p,\rho$ & Nonlinear error bound and sufficient detection rank.\\
$r_s,\ell$ & Low-rank cutoff $\rho-1$ and bits per label.\\
$\alpha,\gamma$ & Slice density threshold and decoded agreement bound.\\
$k,\beta,\xi$ & Tuple length, projection probability and parity gap error.\\
$R,s$ & Rank tracked in Appendix~\ref{app:rank} and tree height.\\
$\rho_{\rm cut},\gamma_{\rm cut}$ & Noise correlation and game value bound for MaxCut.\\
\hline
\end{tabular}
\end{center}

The classical value of a two-prover game allows each answer to depend on
that side's complete question, and no other question. Randomness independent
of the questions does not improve the maximum. Fixing the random tapes
gives deterministic answer functions, whose successes can be averaged.
Product games sample independent constraint occurrences and accept only
if all coordinates accept. Repeated question identifiers retain separate
local answer coordinates.

For a binary vector space $E$ and $g\in E^*$, write
$\chi_g(x)=(-1)^{g(x)}$. A nonzero functional has equally many zero and one
values, so the characters are orthonormal under uniform measure. Since
$|E^*|=|E|$, they form a basis. Hence
\[
 \widehat f(g)=\E_x f(x)\chi_g(x),\qquad
 f(x)=\sum_g\widehat f(g)\chi_g(x),\qquad
 \sum_g|\widehat f(g)|^2=\E_x|f(x)|^2.
\]
For real-valued $f$ and independent additive noise $a$, orthogonality gives
\[
 \E_{x,a}f(x)f(x+a)
 =\sum_g|\widehat f(g)|^2\,\E_a\chi_g(a).
\]
On matrix spaces the pairing is entrywise, or equivalently the trace pairing
with the reverse linear map. For a dual subspace $G\le V^*$, its restriction
rank on $K\le V$ is $\dim(G|_K)$.

For finite probability laws,
$\TV(P,Q)=\frac12\sum_x|P(x)-Q(x)|$.
It bounds the difference of expectations of a function with range length
one. To see this, subtract the minimum and use the positive and negative
parts of $P-Q$, whose masses both equal $\TV(P,Q)$. If $Q$ is positive wherever
$P$ is positive, Cauchy--Schwarz gives
$\TV(P,Q)\le\frac12\sqrt{\chi^2(P\Vert Q)}$, where
$\chi^2(P\Vert Q)=\sum_{x:Q(x)>0}(P(x)-Q(x))^2/Q(x)$.
We compare complete table distributions before conditioning on certificates.

\input{source/components/standard_inputs}
\input{source/components/latent_interface}
\input{source/components/verifier}
\input{source/components/soundness}
\input{source/components/completion}
\input{source/components/maxcut_corollary}

\section{Open questions and finite checks}

At detection $1/8$, can one attain the order $p^{-1}$ suggested by
R17's lower bound~\cite{r17}, uniformly in the output dimension?
For small miss probabilities, improving the sufficient rank would
shorten labels by \eqref{full:eq-inverse-select}. Can we also reduce
$\dim V$ while retaining the same noise guarantees?

\paragraph{Verification scope.}
The latest public version is on the
\href{https://stuarthadfield.me/research-notes/}{author's website}.
The \href{https://github.com/stuartah/research-notes/tree/main/ugc}{GitHub repository}
includes the revision history and
\href{https://github.com/stuartah/research-notes/tree/main/ugc/source/checks}{finite checks}
of small field blocks, the scalar miss estimate, rank examples,
decoding identities and graph constructions. These tests cover individual
examples and do not certify the reduction or its published inputs.
The first-page footnote describes the AI assistance used in preparing
the note and checks. Corrections and further simplifications are welcome.

\paragraph{Attribution and licensing.}
This note adapts OpenAI's \emph{The Unique Games Theorem}~\cite{openai}.
Material adapted from that work remains subject to the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License, Version 2.0}.
Original contributions to this note, including the exposition and
corresponding \LaTeX{} source, are licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International License}.
Other third-party material retains its respective licensing terms.
The Apache license and attribution notice accompany both the PDF and source distribution.

\begingroup\footnotesize
\bibliographystyle{unsrt}
\bibliography{bib}
\endgroup

\appendix
\input{source/components/latent_construction}
\input{source/components/rank_bounds}
\input{source/components/implementation_appendix}
\input{source/components/maxcut_appendix}
\input{source/components/comparison}
\end{document}

%% file: source/components/standard_inputs.tex
\section{Established inputs and their precise scope}\label{sec:standard-inputs}

The reduction uses H\aa stad's parity gap, the Ellis--Kindler--Lifshitz
hypercontractive inequality, and Dinur--Steurer parallel repetition.
We state them and derive the bound on low-rank Fourier mass used below.
Their proofs are external. All arguments specific to this reduction are
included. None assumes Unique Games hardness.

\subsection{A weighted parity promise gap}

A weighted parity instance consists of a finite variable set and a nonempty
list of equation occurrences
\[
 x_{v_{e,1}}+x_{v_{e,2}}+x_{v_{e,3}}=b_e,
 \qquad b_e\in\F,
\]
with positive rational weights $\omega_e$ whose sum is one. Distinct
occurrences have distinct identifiers, even when their equations coincide.
Variable identifiers may repeat within an occurrence. The optimum
$\operatorname{OPT}(E)$ of an instance $E$ is the largest
weighted fraction of satisfied occurrences.

\begin{theorem}[H\aa stad's parity gap, established input]
\label{ext:parity}
For every fixed rational $0<\xi<1/2$, there is a deterministic
polynomial-time reduction from $\mathrm{3SAT}$ to weighted parity instances
with binary-encoded rational weights such that
\[
\begin{aligned}
 \varphi\text{ satisfiable}
   &\Longrightarrow \operatorname{OPT}(E_\varphi)\ge1-\xi,\\
 \varphi\text{ unsatisfiable}
   &\Longrightarrow \operatorname{OPT}(E_\varphi)\le\tfrac12+\xi.
\end{aligned}
\]
The running-time polynomial and its constants may depend on $\xi$.
\end{theorem}

The proof of \cite[Theorem~5.4]{hastad} gives this promise gap.
In that proof the approximation slack $\epsilon$ and the dyadic
test parameter $d$ (H{\aa}stad's $\delta$) are distinct. Take
$\epsilon=\xi$ and choose a positive dyadic $d\le\xi$ small enough
that $(1-d)/((1+d)/2)\ge2-\epsilon$. With the repetition length
chosen for $d$ as in that proof, completeness is at least $1-d$ and
soundness at most $(1+d)/2$. Each verifier choice gives one parity
equation with its rational sampling probability as weight. For fixed
$d$ these equations and weights can be listed in polynomial time.
Omit choices of weight zero. The equation--variable game in
Section~\ref{vrf:section} uses the three positions separately, even if
two of them refer to the same variable.

\subsection{Low-rank Fourier mass of matrix sets}

Put $\mathcal M_{\ell,m}=\Hom(\F^m,\F^\ell)$, with uniform
probability measure. Write $\operatorname{dens}(D)$ for the density of a
set $D\subseteq\mathcal M_{\ell,m}$.
A slice of complexity $c$ is a nonempty affine coset
\[
 M_0+\Hom(\F^m/Q,W_0),
 \qquad Q\le\F^m,\quad W_0\le\F^\ell,
 \qquad c=\dim Q+\operatorname{codim}W_0.
\]
Here the linear maps in the displayed subspace vanish on $Q$ and have
image in $W_0$. Equivalently, choosing bases of $Q$ and $W_0^\perp$
expresses the slice by column and row equations
\begin{equation}\label{ext:eq-slice}
 Mq_j=M_0q_j\quad(1\le j\le\dim Q),
 \qquad d_i^\top M=d_i^\top M_0
     \quad(1\le i\le\operatorname{codim}W_0).
\end{equation}
A set is called \emph{$(t,\alpha)$-restriction global} if its density
is at most $\alpha$ on every slice of complexity at most $t$. Complexity-zero
slices are included, so this also requires $\operatorname{dens}(D)\le\alpha$.

The Fourier characters are
$\chi_J(M)=(-1)^{\operatorname{Tr}(JM)}$, indexed by
$J\in\Hom(\F^\ell,\F^m)$. Write $\Pi_{\le r}$ for orthogonal projection
onto the characters whose indexing map has rank at most $r$. Its
squared $2$-norm on a function is the sum of that function's squared
Fourier coefficients on these ranks. Ranks above $\min\{\ell,m\}$
have zero mass.

\begin{theorem}[Ellis--Kindler--Lifshitz hypercontractivity, established input]
\label{ext:level}
Let $r\ge1$ and $0<\alpha\le1$. If
$\one_D:\mathcal M_{\ell,m}\to\{0,1\}$ is
$(r,\alpha)$-restriction global, then $h=\Pi_{\le r}\one_D$ satisfies
\begin{equation}\label{ext:eq-level}
 \|h\|_4^4\le 2^{115r^2}\alpha\|h\|_2^2.
\end{equation}
This holds for all positive finite dimensions $\ell,m$.
\end{theorem}

This is \cite[version~2, Corollary~8.3]{ekl}, specialized to the
binary field. Its hypothesis concerns the original indicator
$\one_D$. Their restrictions fix a map on a subspace of its domain
and fix its composition with the quotient by a subspace of its
codomain. These are precisely the affine cosets above. The squared
$2$-norm of the restricted indicator equals the relative density of
$D$ there. The conclusion estimates the entire low-rank projection,
including the constant term.

\begin{corollary}[Low-rank mass under slice density bounds]
\label{ext:set-inverse}
If $r\ge1$, $0<\alpha\le1$ and $D$ has density at most $\alpha$
on every slice of complexity at most $r$, then
\begin{equation}\label{ext:eq-low-rank}
 \|\Pi_{\le r}\one_D\|_2^2\le (2^{115r^2}\alpha)^{1/3}\operatorname{dens}(D).
\end{equation}
\end{corollary}
\begin{proof}
Put $h=\Pi_{\le r}\one_D$ and $m_2=\|h\|_2^2$. Orthogonality,
H\"older's inequality and Theorem~\ref{ext:level} give
\[
 m_2^4=\langle h,\one_D\rangle^4
 \le \|h\|_4^4\operatorname{dens}(D)^3
 \le 2^{115r^2}\alpha m_2\operatorname{dens}(D)^3.
\]
If $m_2>0$, divide by $m_2$ and take cube roots. For $m_2=0$
the claim holds immediately.
\end{proof}

\begin{remark}[The ordinary matrix walk]
The shortcode walk adds $al^\top$ for independent uniform
$a\in\F^\ell,l\in\F^m$, including zero. Its eigenvalue at $J$ is
$\E_{a,l}(-1)^{l^\top Ja}=\Prob_a[Ja=0]=2^{-\rank J}$.
For nonempty $D$ as in Corollary~\ref{ext:set-inverse} with $\alpha=2^{-115r^2-6r}$, the probability
that this walk stays in $D$ from a uniform point of $D$ is at most
$2^{-2r}+2^{-r-1}$, by splitting the Fourier sum at rank $r$
and dividing by $\operatorname{dens}(D)$. For background on
constant-output extraction and expansion see
\cite[Lemma~2.3]{bks} and \cite[2018 revision~2, Theorem~1.12]{kms}.
Section~\ref{snd:section} uses the low-rank mass directly, before
weighting it by the walk eigenvalues.
\end{remark}

\subsection{Parallel repetition with arbitrary answer alphabets}

A finite bipartite projection game has question sets $U,V$, finite answer
alphabets on each side, and a probability distribution on constraint
occurrences $e=(u_e,v_e,\pi_e)$. Here $\pi_e$ maps an answer at $u_e$ to
its required answer at $v_e$. The same model also permits partial maps.
Its classical value is the maximum acceptance probability over answer
functions, each depending only on that side's question. Parallel
occurrences and arbitrary nonnegative occurrence weights are allowed.
The product $G^{\otimes n}$ samples $n$ independent occurrences and
accepts only when all $n$ coordinate constraints are satisfied.

\begin{theorem}[Dinur--Steurer, established input]
\label{ext:parallel}\label{input:repetition}
If a finite projection game has $\operatorname{val}(G)\le\rho<1$, then
for every positive integer $n$,
\begin{equation}\label{ext:eq-exact-repetition}
 \operatorname{val}(G^{\otimes n})
   \le\left(\frac{2\sqrt\rho}{1+\rho}\right)^{n/2}.
\end{equation}
In particular, for $0<g<1$,
\begin{equation}\label{ext:eq-repetition}
 \operatorname{val}(G)\le1-g
 \quad\Longrightarrow\quad
 \operatorname{val}(G^{\otimes n})\le(1-g^2/16)^n.
\end{equation}
These bounds are independent of the question-set sizes and answer-alphabet
sizes, and require no regularity of the question distribution.
\end{theorem}

Equation~\eqref{ext:eq-exact-repetition} is
\cite[Theorem~1.1]{ds}, and \eqref{ext:eq-repetition} is its
Corollary~1.2. Section~2.1 explicitly allows weighted and parallel edges.
Section~2.2 defines the independent product used here. Interchanging the
prover names matches their convention for the projection direction.
Different side alphabets can be placed in a common alphabet by permitting
accepting answers only of the required type. For completeness, if
$\rho=1-g$, the per-coordinate factor in
\eqref{ext:eq-exact-repetition} is
\[
 \left(1-\frac{g^2}{(2-g)^2}\right)^{1/4}
 \le1-\frac{g^2}{4(2-g)^2}
 \le1-\frac{g^2}{16},
\]
where the first inequality is the tangent-line bound for the concave
function $x\mapsto(1-x)^{1/4}$.

Private randomness and shared randomness independent of the questions do
not improve classical value. Fix all such randomness before questions
arrive to obtain deterministic answer functions, and average their success
probabilities. This does not apply to advice correlated with questions
on the other side. The soundness proof
explicitly reconstructs local answer functions on clean coordinates before
invoking Theorem~\ref{ext:parallel}. The final conversion to a simple
unweighted bipartite game is also proved directly, without a separate
degree regularization theorem.

%% file: source/components/latent_interface.tex
\section{The latent gadget used by the verifier}\label{sec:latent-interface}

The verifier needs additive noise with two different effects. It should
rarely change an honest nonlinear evaluation, while sufficiently many
linear measurements that distinguish enough output directions should
detect it with probability as close to one as the soundness target
requires. The construction and analysis are in
Appendices~\ref{sec:latent-construction} and~\ref{app:rank}.

\begin{theorem}[Noise with a prescribed miss bound]\label{thm:quantitative-latent}
Fix $0<p\le1$ and $0<\delta_0\le1/2$. For each integer $n\ge4$ put
$U_n(p)=(1-p^3/2)^n+(n+2)2^{-3n}$. Choose
\begin{equation}\label{eq:quantitative-latent-parameters}
 \rho=\min\{n\ge4:U_n(p)\le\delta_0/4\},\qquad r_s=\rho-1.
\end{equation}
For every integer $\ell\ge\rho$, there are a finite binary space
$V\supset K=\mathbb F_2^\ell$, a map $C:V\to K$, and a rational noise law
$\mu$ such that
\[
 C(x+k)=C(x)+k\quad(x\in V,k\in K),\qquad
 \mathbb P_{x\text{ uniform},\,a\sim\mu}[C(x+a)\ne C(x)]\le p,
\]
where $x$ and $a$ are independent. Every linear subspace $G\le V^*$ whose
restriction to $K$ has rank at least $\rho$ satisfies
\[
 \mathbb P_{a\sim\mu}[\exists g\in G:g(a)=1]\ge1-\delta_0/4.
\]
Thus $\rho=O(p^{-3}\log(1/\delta_0))$. For rational $p,\delta_0$, all finite data can be found by a
terminating deterministic algorithm.
\end{theorem}

The test involves rational arithmetic for rational inputs. Since
$(n+2)2^{-3n}\le 2^{-n}$ for $n\ge4$, we have
$U_n(p)\le 2\exp(-np^3/2)$. The search terminates within the stated
order. Also $2^{-\rho}<U_\rho(p)$, so $2^{-r_s}<\delta_0/2$.
For example, \eqref{eq:quantitative-latent-parameters} gives $\rho=33$
at $(p,\delta_0)=(1/2,1/2)$ and $\rho=1495$ at $(1/5,1/100)$.
These are sufficient ranks. The ambient dimension of $V$ can be
much larger than the output dimension $\ell$.

%% file: source/components/verifier.tex
\section{The parity game and affine tables}\label{vrf:section}

We now give the outer construction of~\cite[Sections 2 and 4]{openai}.
We identify tables as in Khot--Safra~\cite{ks}, and use translations
to build in the response rule called \emph{folding}~\cite{bgs}.
We prove both properties explicitly for these tables.

\subsection{A game with one question per variable}

Let $E$ be the weighted parity instance from Theorem~\ref{ext:parity},
with occurrence weights $\omega_e$, variable set $X$ and equations
$x_{v_{e,1}}+x_{v_{e,2}}+x_{v_{e,3}}=b_e$. In the projection game
$G_E$ sample $e\sim\omega$ and a uniform position $j\in[3]$.
The equation player receives $e$ and gives three bits of parity $b_e$.
The variable player receives only $v_{e,j}$ and gives one bit.
The constraint compares that bit with the $j$th local bit.
The answer alphabets have sizes four and two, respectively.

A repeated variable may have distinct \emph{local} bits at different
positions of the equation answer. Its variable answer is still unique.
Consequently the question pair need not determine $j$. This is a
projection game with parallel constraint occurrences, as allowed in
Theorem~\ref{ext:parallel}. A variable strategy gives an assignment
on $X$. For a satisfied equation the three assigned bits can be
returned unchanged. For a violated one a best response flips exactly
one of them, agreeing on two positions. Maximizing over assignments,
\begin{equation}\label{vrf:ordinary-gap}
 \operatorname{val}(G_E)
 =1-\frac{1-\operatorname{OPT}(E)}3
 \le\frac{13}{15}\qquad\text{if }\operatorname{OPT}(E)\le\frac35.
\end{equation}
The parity gap gives this NO bound whenever $0<\xi\le1/10$.
We therefore work with the original occurrences throughout.

\subsection{Tuples and answer coordinates}

Fix an integer $k\ge1$. An equation question is the ordered tuple
$U=(e_1,\ldots,e_k)$ sampled from $\omega^{\otimes k}$. Every block has its
own local answer coordinates, even when IDs repeat in different blocks.
In block $i$ a satisfying answer is represented by its first two bits
$(x_i,y_i)$. Its third bit is $b_{e_i}+x_i+y_i$. Put
\[
 L_U=\F^{1+2k},\qquad m=1+2k.
\]
With the extra coordinate $t_0$, the third bit becomes the linear form
$b_{e_i}t_0+x_i+y_i$. Vectors with $t_0=1$ are exactly the valid
answers to $U$. We call $t_0$ the homogeneous coordinate.

For any rational $0<\beta<1$, independently in every block retain its
equation with probability $1-\beta$, or retain just the variable at a
uniform position $j\in[3]$ with probability $\beta$. The resulting question
$O$ records, at each ordered block index, either an equation occurrence ID
or a variable ID. The selected position $j$ is part of the sampling
experiment. The singleton question itself contains just its variable ID.
A singleton answer is its actual bit. Let $L_O$ have one homogeneous
coordinate, two coordinates per equation block, and one per singleton.
The affine answer projection has the linear extension
\begin{equation}\label{vrf:projection}
 \bar\pi:L_U\longrightarrow L_O,
 \qquad t_0\longmapsto t_0,
 \qquad
 z_i=\begin{cases}
 x_i,&j=1,\\
 y_i,&j=2,\\
 b_{e_i}t_0+x_i+y_i,&j=3
 \end{cases}
\end{equation}
on a singleton block, and is the identity on a retained equation.
For each fixed $t_0$, every singleton bit and every retained equation
coordinate can be chosen independently, so $\bar\pi$ is
surjective. These maps are called permitted projections. Their class does
not depend on $\beta$.

We also allow blocks to be omitted altogether, retaining their positions
as identifiers. A question $Q$ of this form has homogeneous answer space
$L_Q$ defined by its remaining blocks. Write $e_{0,Q}\in L_Q^*$ for the
functional reading $t_0$. A question with no blocks still has $L_Q=\F$.
All projected questions considered here arise from a compatible equation
tuple. Repeated IDs across blocks never identify local answer coordinates.

\subsection{Canonical keys for affine tables}

Fix finite latent data $(V,K,C,\mu)$, where $K=\F^\ell\le V$, and choose a
linear splitting $V=K\oplus W$. A table on $Q$ maps each valid answer affinely into $V$.
Equivalently it is a linear map
$P:L_Q\to V$. The slope columns and intercept specify its unique linear
extension. We give every such pair $(Q,P)$ a canonical key.

Write $c\in V$ for the intercept. On an equation block write its slope
contribution as $a_i x_i+d_i y_i$. If its binary rank is two, retain the
equation occurrence, its block index, and these two slope columns. If its
rank is zero, omit the block. A rank-one block has exactly one of
\[
 (a_i,d_i)=(v,0),\quad(0,v),\quad(v,v),\qquad v\in V\setminus\{0\}.
\]
Replace it by a singleton with the variable ID at position one, two, or
three, respectively, and slope $v$ on its actual bit. In the third case,
\[
 v(x_i+y_i)=v z_i+b_{e_i}v t_0,
\]
so also add $b_{e_i}v$ to the intercept. An existing singleton is retained
with its ID and slope if the slope is nonzero, and omitted otherwise.

The resulting support records every retained block index, its equation or
singleton tag, and its ID. An equation uses the first and second bits
of its occurrence. A singleton uses its actual-bit coordinate.
Let $L_{\rm supp}$ be its homogeneous answer space. If $J_3$ is the set of
equation blocks reduced to their third bit, the reduced table has intercept
\begin{equation}\label{vrf:reduced-intercept}
 \widetilde c=c+\sum_{i\in J_3}b_{e_i}v_i.
\end{equation}
Together with the retained slopes this specifies
$\widetilde P:L_{\rm supp}\to V$. Let
$\rho_{Q,P}:L_Q\to L_{\rm supp}$ retain the corresponding actual bits,
retained equation coordinates, and $t_0$, while discarding omitted blocks.
This is surjective by blockwise independence. The displayed block identities
give
\begin{equation}\label{vrf:factorization}
 P=\widetilde P\rho_{Q,P}.
\end{equation}
Surjectivity makes $\widetilde P$ unique for this factorization.

The \emph{key} is the support together with the whole reduced map
$\widetilde P$, including its intercept. Equal keys therefore mean equal
retained coordinates with equal positions, tags, and IDs, and equal affine
maps on those coordinates. Slopes alone are insufficient. Keeping local
coordinates separate also prevents accidental identifications caused by
repeated variable IDs in different blocks.

\begin{lemma}[Exact compatibility under projection]\label{vrf:key-sharing}
If $\bar\pi:L_U\to L_O$ is permitted and $P':L_O\to V$, then
$(U,P'\bar\pi)$ and $(O,P')$ have the same key.
\end{lemma}
\begin{proof}
Retained equation blocks have the same two slopes on both sides and reduce
identically. A zero singleton slope disappears on both sides. A nonzero
singleton slope $v$ pulls back to $(v,0)$, $(0,v)$, or $(v,v)$, and its
reduction retains exactly the same singleton ID at the same block index.
At position three, pulling back first adds $b_e v$ to the intercept, and
reducing the resulting rank-one block adds it again. These terms cancel
over $\F$. The corrections from all retained equation blocks agree on both
sides. Thus supports, slopes, and reduced intercepts coincide.
\end{proof}

Let the key universe consist of the keys of all tables on all $U\in E^k$.
Every table on a compatible projected question has a key in this universe
by the preceding lemma, pulling it back from any compatible $U$.

\subsection{Translation orbits and Unique Games constraints}

For $h\in K$, adding $h$ to a key's reduced intercept defines a translation
action on the key universe. It is realized by replacing a table $P$ with that key by $P+h e_{0,Q}$. Hence the universe is closed under the action, and
the action is free because the key includes its intercept. Each orbit has
one representative whose reduced intercept has zero $K$ component under
$V=K\oplus W$. A vertex of the matrix game is such an orbit, and its
alphabet is exactly $K$.

For a table $(Q,P)$, let $c(Q,P)\in K$ be the $K$ component of its reduced
intercept, and let $v(Q,P)$ be its representative after subtracting this
component. Adding the removed translation back to a vertex labeling
$\lambda$ gives the table response
\[
 F_Q(P)=\lambda(v(Q,P))+c(Q,P)\in K.
\]
Every such response satisfies both identities
\begin{align}
 F_Q(P+h e_{0,Q})&=F_Q(P)+h &&(h\in K),
 \label{vrf:folding}\\
 F_U(P'\bar\pi)&=F_O(P') &&\text{for every compatible }U,O,\bar\pi,P'.
 \label{vrf:sharing}
\end{align}
Indeed the first operation changes only the removed $K$ component, whereas
equal keys have the same representative and removed component. The second
identity follows from Lemma~\ref{vrf:key-sharing}. Thus projected responses
come from the same labeling, with exact consistency already built into
the vertices.

The weighted matrix game $H$ samples independently
\[
 U\sim\omega^{\otimes k},\qquad
 P\text{ uniformly in }\Hom(L_U,V),\qquad
 a\sim\mu,\qquad l\text{ uniformly in }L_U^*.
\]
It accepts exactly when
\begin{equation}\label{vrf:matrix-test}
 F_U(P)=F_U(P+a l),\qquad (a l)(z)=a\,l(z).
\end{equation}
For the two tables let $v_0,v_1$ be their orbit vertices and $c_0,c_1$
the translations added back to their responses. This sample is one constraint occurrence
\[
 \lambda(v_1)=\lambda(v_0)+c_0+c_1.
\]
Addition by $c_0+c_1$ is a bijection of $K$. Thus $H$ is a weighted Unique
Games instance, rather than a many-to-one projection instance. Loops and
parallel occurrences are allowed at this intermediate stage, each with
its own sampling weight. The sparse projection $O$ is used solely in the
soundness analysis and is not another constraint of $H$.

\begin{lemma}[Completeness]\label{vrf:complete}
Suppose $\operatorname{OPT}(E)\ge1-\xi$ and
\[
 C(x+h)=C(x)+h\quad(h\in K),\qquad
 \Prob_{x\text{ uniform in }V,\ a\sim\mu}
       [C(x+a)\ne C(x)]\le p.
\]
Then $\operatorname{val}(H)\ge1-k\xi-p/2$.
\end{lemma}
\begin{proof}
Fix a bit assignment satisfying weight at least $1-\xi$. For every reduced
support choose an actual answer as follows. At a singleton use that
variable's assigned bit. At an equation use the assigned first two bits
and set its third bit to satisfy the equation. This rule depends only on
the support IDs and gives a valid homogeneous answer $z_{\rm supp}$ with
first coordinate one.

For a vertex representative with reduced map $\widetilde P_0$, set
$\lambda=C(\widetilde P_0 z_{\rm supp})$. This is well defined because
the representative contains both the support and the whole map. If the
actual key has removed translation $c$, then
$\widetilde P=\widetilde P_0+c e_{0,\rm supp}$ and the identity $C(x+h)=C(x)+h$ gives
\[
 F_Q(P)=C(\widetilde P_0z_{\rm supp})+c
       =C(\widetilde Pz_{\rm supp}).
\]

With probability at least $1-k\xi$, every occurrence in $U$ is satisfied
by the assignment. On such a tuple, let $z_U\in L_U$ be its full assigned
answer. All support answers arising from all tables are then projections
of this single $z_U$. Factorization~\eqref{vrf:factorization} makes the two
responses in the test
\[
 C(Pz_U),\qquad C(Pz_U+a\,l(z_U)).
\]
Since its first coordinate is one, $z_U\ne0$. The evaluation map
$P\mapsto Pz_U$ is surjective onto $V$ and hence sends uniform $P$ to
uniform $x\in V$. Indeed, if $q$ is linear with $q(z_U)=1$, then
$P(z)=xq(z)$ realizes any prescribed $x$. Also $l(z_U)$
is a fair bit independent of $P$ and $a$. When that bit is zero the
responses agree. When it is one their disagreement probability is at
most $p$. Conditional failure is therefore at most $p/2$. A union bound
with the probability of an unsatisfied occurrence in $U$ proves the claim.
\end{proof}

All auxiliary dimensions and the tuple length are fixed before the input
formula varies. The per-tuple table and noise spaces are fixed finite sets.
The table construction and its rational weights therefore have
polynomial encoding length. Appendix~\ref{app:matrix-encoding} gives the
complete enumeration argument.

%% file: source/components/soundness.tex

\section{From accepting tables to local answers}
\label{snd:section}

Fix the latent gadget and the verifier. We prove soundness using only
the response identities \eqref{vrf:folding} and \eqref{vrf:sharing}.
They describe how responses change under translations and agree under
projection.

The proof has two stages. High table-test acceptance first gives a fixed
positive probability of agreement between local equation and projected
answers. The next section bounds every such pair by repetition on the
clean coordinates. The certificate is selected from the equation side's
message without access to the projected question or projection map.
The projected side samples a frequency from its full Fourier distribution
using only its own message. We compare complete table distributions
before conditioning on a certificate.

Fix rational parameters $0<p\le1$ and $0<\delta_0\le1/2$.
Use the rank threshold $\rho$ from Theorem~\ref{thm:quantitative-latent},
so detection at ranks at least $\rho$ is at least $1-\delta_0/4$.
Choose the slice parameters and output dimension by
\begin{equation}\label{snd:folding-size}
 r_s=\rho-1,\qquad \alpha=2^{-115r_s^2}(\delta_0/64)^3,\qquad
 \ell\ge\rho,\qquad 2^{-(\ell-r_s)}<\alpha/8.
\end{equation}
The rank test gives $2^{-r_s}<\delta_0/2$ and $r_s\ge3$.
Choosing the density cutoff from $\delta_0$ directly avoids a
second rank constraint for the covering argument.
Construct the latent data at this $\ell$ and fix a linear complement
$V=K\oplus W$, where $K=\F^\ell$. These choices precede the tuple length.

For a tuple length $k$, let $\mathcal Q_k$ contain the equation questions
$U$ and their permitted projected questions $O$.  Write a table on any
$Q\in\mathcal Q_k$ as $(M,T)$, where
$M:L_Q\to K$ and $T:L_Q\to W$.  Fix an arbitrary family
\[
 F_Q:\Hom(L_Q,V)\longrightarrow K
\]
satisfying \eqref{vrf:folding} and \eqref{vrf:sharing} for every
question and permitted projection.
The two response rules may use this fixed family. Each rule is a finite
function of its own message. Game value does not require efficient rules.
Write $e_0^\top$ for the functional reading the homogeneous coordinate
of the relevant answer space.

\subsection{Low-rank mass from the latent test}

Sample $U\sim\omega^{\otimes k}$, independently of uniform $M,T$, and
put $m=\dim L_U=1+2k$. At fixed $U,T$, encode the response by its vector
of indicators
\[
 H_{U,T}(M)=\big(\one_{\{F_U(M,T)=u\}}\big)_{u\in K}.
\]
Project each component in the matrix variable $M$ by
$\Pi=\Pi_{\le r_s}$ from Corollary~\ref{ext:set-inverse}. For vectors we
sum the squared $L^2$ norms of the components, so $\|H_{U,T}\|_2^2=1$.

\begin{lemma}[Spectral concentration]\label{snd:spectral}
If the latent table test accepts with probability at least $\delta_0/2$, then
\begin{equation}\label{snd:surrogate}
 \E_{U,T}\|\Pi H_{U,T}\|_2^2\ge\delta_0/4.
\end{equation}
\end{lemma}
\begin{proof}
For $\sigma\in K^*$ use the sign function
\[
 f_{U,\sigma}(P)=(-1)^{\sigma(F_U(P))}
\]
and its normalized Fourier coefficients. Fix a basis
$e_0,\ldots,e_{m-1}$ of $L_U$.  A frequency is a list
$g=(g_0,\ldots,g_{m-1})$ of elements of $V^*$, with character
\[
 \chi_g(P)=(-1)^{\sum_i g_i(Pe_i)}.
\]
The latent update $P\mapsto P+a l$ of \eqref{vrf:matrix-test} has eigenvalue
\[
 \Lambda_g=\E_{a\sim\mu,l}(-1)^{\sum_i l_i g_i(a)}
 =\Prob_{a\sim\mu}[g_i(a)=0\text{ for every }i].
\]
Indeed, the average over $l$ is zero unless all displayed scalar
coefficients vanish, when it is one.  Thus $0\le\Lambda_g\le1$.
If the restrictions $g_i|_K$ span dimension at least $\rho$, the latent
detection property applied to $\spanof\{g_i\}$ gives
$\Lambda_g\le\delta_0/4$.

Expanding the equality indicator by a uniform character of $K$, and then
using Fourier orthogonality, expresses the latent acceptance as
\[
 \E_{U,\sigma}\sum_g |\widehat f_{U,\sigma}(g)|^2\Lambda_g.
\]
Parseval gives total squared mass one for every sign function. Let $b$
be the average mass on restriction ranks below $\rho$. Then
\[
 \delta_0/2\le b+(1-b)\delta_0/4\le b+\delta_0/4,
\]
so $b\ge\delta_0/4$.

For fixed $U,T$, character orthogonality on the output space gives
\[
 \|\Pi H_{U,T}\|_2^2=\E_\sigma\|\Pi f_{U,\sigma}(\cdot,T)\|_2^2.
\]
Indeed, the character sum of the indicators with coefficients
$(-1)^{\sigma(u)}$ equals $f_{U,\sigma}(\cdot,T)$, and $\Pi$ is linear.
The frequency of $g$ in $M$ has rows $g_i|_K$ and hence rank
$\dim\spanof\{g_i|_K\}$. Parseval in $T$ now identifies the average
in \eqref{snd:surrogate} with exactly the mass on ranks below $\rho$.
\end{proof}

\subsection{Covering with a single bound on rows and columns}

For fixed $(U,T)$ put $f(M)=F_U(M,T)$ on $\mathcal M=\Hom(L_U,K)$.
For each subspace of $K^*$ of dimension $0\le d<r_s$ take one
map $A:K\to\F^d$ whose rows are its reduced row echelon basis.
This changes no row fiber, since a change of basis simply relabels
its right-hand side.
Call a nonempty row fiber $AM=S$ \emph{good} if there exist column
conditions
\begin{equation}\label{snd:constant-slice}
 AM=S,\qquad Mq_j=t_j\quad(1\le j\le r_s-d)
\end{equation}
leaving a nonempty slice on which $f(M)=u$ for at least an $\alpha/2$
fraction of matrices, for some $u\in K$. Shorter column lists are padded
by zero equations. The case $d=0$ allows a fiber with no row constraints.

As in Elboim~\cite[Lemma~3]{elboim}, take the union of all good row
fibers. We bound the low-rank mass of the uncovered points in each
output class using Corollary~\ref{ext:set-inverse}.

\begin{lemma}[Covering by good row fibers]\label{snd:cover}
Let $B_{U,T}$ be this union over all allowed $d,A,S$. Under the
hypothesis of Lemma~\ref{snd:spectral},
\begin{equation}\label{snd:cover-bound}
 \Prob_{U,T,M}[M\in B_{U,T}]
 \ge\left(\sqrt{\delta_0/4}-\sqrt{\delta_0}/8\right)^2\ge\delta_0/8.
\end{equation}
\end{lemma}
\begin{proof}
Write $B=B_{U,T}$ and $H=H_{U,T}$. Each component of
$G=\one_{B^c}H$ is the indicator of $D_u=f^{-1}(u)\setminus B$.
On every slice of complexity at most $r_s$, the density of $D_u$ is
at most $\alpha/2$. Indeed, if the slice uses $d<r_s$ rows and has
higher density, its row fiber is good and the whole slice is in $B$.
If it uses $r_s$ rows, it has no columns. Translations
$M\mapsto M+he_0^\top$ for $h\in\ker A$ stay in that fiber and shift
the output by $h$ under folding. Each output has density at most
$2^{-\dim\ker A}\le2^{-(\ell-r_s)}<\alpha/8$ there.

Corollary~\ref{ext:set-inverse} applied to each component gives
$\|\Pi G\|_2^2\le(\delta_0/64)\|G\|_2^2$. In the joint $L^2$
norm over $U,T,M$, the triangle inequality and projection contraction give
\[
 \sqrt{\delta_0/4}\le\|\Pi H\|_{L^2}
 \le\|\one_B H\|_{L^2}+\|\Pi G\|_{L^2}
 \le\sqrt{\Prob[M\in B]}+\sqrt{\delta_0}/8.
\]
The square
in \eqref{snd:cover-bound} is at least $9\delta_0/64$.
\end{proof}

For each good message $(U,T,A,S)$ choose the column constraints and
output $u$ in \eqref{snd:constant-slice} by a fixed deterministic rule.
These data are its \emph{slice certificate}. Write $Z=\spanof\{q_j\}$.
The list of candidate equation answers satisfies
\begin{equation}\label{snd:answer-list}
 \mathcal A=Z\cap\{z:e_0^\top z=1\},\qquad
 1\le|\mathcal A|=2^{\dim Z-1}\le2^{r_s-d-1}.
\end{equation}
Indeed, if $e_0^\top$ vanished on $Z$, the translations in the preceding
proof would also preserve the chosen column conditions, contradicting
the density required for goodness.

Independently of $U,T,M$, sample a canonical row map $A$ with
probability proportional to the reciprocal of the lower bound on
its conditional column probability. Explicitly, write $d=\rank A$ and put
\[
 w_d=2^{(\ell-d)(r_s-d)},\qquad
 Z_{\rm row}=\sum_A w_{\rank A},\qquad
 \Prob[A=A_0]=w_{\rank A_0}/Z_{\rm row}.
\]
There is a single map of rank zero. For $d\ge1$, counting ordered
independent rows and dividing by the number of bases of their span
gives the following bound on the number of maps of rank $d$,
\[
 \prod_{i=0}^{d-1}\frac{2^\ell-2^i}{2^d-2^i}
 \le 2^{d(\ell-d)}\prod_{j=1}^d(1-2^{-j})^{-1}
 \le 4\cdot2^{d(\ell-d)}.
\]
Indeed, the product of the factors $1-2^{-j}$ is at least
$(1/2)(3/4)(1-\sum_{j\ge3}2^{-j})>1/4$. Hence
\[
 Z_{\rm row}\le 2^{\ell r_s}
 \left(1+4\sum_{d\ge1}2^{-d r_s}\right)
 \le 2\cdot2^{\ell r_s},
\]
where the last step uses $r_s\ge3$.

\begin{lemma}[Useful advice and its chosen columns]\label{snd:good-advice}
Suppose that the latent table test accepts with probability at least
$\delta_0/2$. Let $J$ be the event that $(U,T,A,AM)$ is good and $M$
satisfies the columns of its chosen certificate. Then
\begin{equation}\label{snd:g0}
 \Prob[J]\ge g_0,\qquad g_0=\frac{\delta_0}{16}\,2^{-\ell r_s}.
\end{equation}
\end{lemma}
\begin{proof}
For fixed $A$, let $B_A$ be the union of its good row fibers at
$(U,T)$. Conditional on a good message $(U,T,A,AM)$, the uniform
matrix $M$ ranges over a translate of $\Hom(L_U,\ker A)$.
Each of the $r_s-d$ column constraints fixes at most $\ell-d$
independent bits there, since $\dim\ker A=\ell-d$. The chosen
conditions are consistent, so they hold with conditional probability
at least $1/w_d$. Averaging first over the message and then over $A$ gives
\[
 \Prob[J]\ge
 \frac{1}{Z_{\rm row}}\sum_A\Prob_{U,T,M}[M\in B_A]
 \ge\frac{\Prob_{U,T,M}[M\in B_{U,T}]}{Z_{\rm row}}.
\]
Apply Lemma~\ref{snd:cover} and the bound on $Z_{\rm row}$.
A matrix witnessing membership in $B_A$ need not itself satisfy
the chosen columns.
\end{proof}

\subsection{Comparing the table distributions}

Sample $U\sim\omega^{\otimes k}$.  Independently in each block, retain
its equation with probability $1-\beta$, or retain a uniformly selected
variable position with probability $\beta$.  The resulting question $O$
records the retained equation or variable ID at each ordered block position.
The selected position of a singleton, and the map $\bar\pi:L_U\to L_O$,
are not additional inputs to either prover.  Sample $A$ independently as in
Lemma~\ref{snd:good-advice}. Draw $T_O:L_O\to W$ and $M_O:L_O\to K$
independently and uniformly, and set $S_O=AM_O$.
The two local messages are exactly
\begin{equation}\label{snd:messages}
 (U,A,T_O\bar\pi,S_O\bar\pi),\qquad
 (O,A,T_O,S_O).
\end{equation}
Each answer must have homogeneous coordinate one.  The experiment accepts
when $\bar\pi a_U=a_O$.  The hidden matrix $M_O$ is not sent beyond its
row advice $S_O$.  For analysis, write $D=(U,O,\bar\pi,A,T_O,S_O)$ for the combined
data. Neither response rule receives this whole tuple.

\begin{lemma}[Comparison of complete table distributions]\label{snd:padded-law}
Put $n=|V|$.  Conditional on every $U$, the total variation distance
between the complete pulled-back table
$(M_O\bar\pi,T_O\bar\pi)$ and an unrestricted uniform table on $U$
is at most
\begin{equation}\label{snd:tv}
 v_k=\frac12\sqrt{\left(1+\frac{n-1}{3}\beta^2\right)^k-1}.
\end{equation}
The estimate is independent of the equation IDs and right-hand sides.
It also holds for the joint laws after adjoining $U$ and independent $A$.
\end{lemma}
\begin{proof}
Combine $M,T$ into a $V$-valued table.  On an equation block let $P_0$
be the uniform law of its two slope columns in $V^2$.  If that block is
projected, the pulled-back slope pair has law $Q_0$, the equally weighted
mixture of $(v,0),(0,v),(v,v)$ for uniform $v\in V$.
The likelihood ratio $Q_0/P_0$ is $n$ at $(0,0)$, $n/3$ at the other
$3(n-1)$ points of those lines, and zero elsewhere.  Thus
\[
 \chi^2(Q_0\Vert P_0)=(n-1)/3.
\]
For the mixture $(1-\beta)P_0+\beta Q_0$ the divergence is
$\beta^2(n-1)/3$.  The blocks are independent, including when their IDs
repeat, because the tables use separate local coordinates.  Multiplying
their likelihood ratios gives the expression under the square root in
\eqref{snd:tv}. The usual Cauchy--Schwarz bound on total variation gives
the prefactor one half.

For a third-position singleton with right-hand side $b_e$, pullback adds
$b_ev$ to the intercept.  The original intercept of the table on $O$ is
independent and uniform in $V$.  Adding the sum of these shifts therefore
leaves the pulled-back intercept uniform and independent of every slope and
projection choice.  The slope calculation proves the estimate for the
whole table, including its intercept.  Averaging over $U$ and adjoining
independent $A$ preserves the bound.
\end{proof}

Define fixed rational constants
\begin{equation}\label{snd:constants}
 \gamma_1=\frac{\alpha g_0}{8},\qquad
 \gamma=8\gamma_1=\alpha g_0.
\end{equation}
Here $\gamma_1$ is a lower bound on the expected score after transfer,
and $\gamma$ bounds the resulting agreement probability from below.
They depend only on the fixed latent and slice data, independently of
the instance, tuple length, or labeling.  Choose
\begin{equation}\label{snd:b0}
 0<b_0\le1,\qquad x:=\frac{n-1}{3}b_0^2\le\gamma_1^2,
 \qquad k=t^2,\quad\beta=b_0/t
\end{equation}
for integer $t\ge2$.  For example, $b_0=\gamma_1/(2n)$ satisfies the
displayed rational conditions.  Here $b_0$ is the fixed projection constant. All sampling probabilities
are rational.
Since $\gamma_1\le1/8$, the number $x$ lies in $[0,1]$.
Using $e^x-1\le2x$,
Lemma~\ref{snd:padded-law} gives, uniformly in $t$,
\begin{equation}\label{snd:fixed-tv}
 v_k\le\sqrt{x/2}\le\gamma_1/\sqrt2<\gamma_1.
\end{equation}
The fixed bound $v_k<\gamma_1$ is enough for transfer and need not
decrease as $t$ grows. The rate $\beta=b_0/\sqrt{k}$ follows the earlier
virtual-table method of Khot--Safra~\cite{ks}. The calculation here
includes the affine intercept.

\subsection{Transferring the selected slice certificate}

\begin{lemma}[Transfer of the chosen certificate]\label{snd:transfer}
For combined data $D$, let $p_D$ be the conditional probability that
the hidden matrix $M_O$ satisfies the transferred column conditions
\begin{equation}\label{snd:projected-columns}
 AM_O=S_O,\qquad M_O\bar\pi q_j=t_j\quad(1\le j\le r_s-d)
\end{equation}
of the pulled-back $U$ message, taking $p_D=0$ off good advice.
If $p_D>0$, let $q_D$ be the fraction of this slice on which
$F_O(M_O,T_O)=u$, and otherwise set $q_D=0$. Under latent test
acceptance at least $\delta_0/2$ and \eqref{snd:b0},
\begin{equation}\label{snd:score-bound}
 \E_D\,p_D(q_D-\alpha/4)\ge\gamma_1.
\end{equation}
\end{lemma}
\begin{proof}
First use unrestricted $U,T,A,M$. Let $J$ be the event in
Lemma~\ref{snd:good-advice}, and let $E_u$ mean $F_U(M,T)=u$ for the
chosen output, taken false off good advice. Conditional on a good
message and its column conditions, $M$ is uniform on the corresponding
slice. Thus $\Prob[J\cap E_u]\ge(\alpha/2)\Prob[J]$.
The score $\psi=\one_J(\one_{E_u}-\alpha/4)$ has range in
$[-\alpha/4,1-\alpha/4]$, of length one, and expectation at least
$\alpha g_0/4=2\gamma_1$.
Both events depend only on $(U,A,M,T)$, so the comparison of complete
table distributions \eqref{snd:fixed-tv} gives expectation at least
$\gamma_1$ under pullback. We use this comparison before any
conditioning on the projection or the advice.

Now fix $D$. The pulled-back $U$ message fixes the certificate whenever
the advice is good. The hidden $M_O$ is uniform subject to $AM_O=S_O$.
By sharing,
\[
 F_U(M_O\bar\pi,T_O\bar\pi)=F_O(M_O,T_O).
\]
The conditional expectation of the score is therefore $p_D(q_D-\alpha/4)$.
Averaging gives \eqref{snd:score-bound}.
\end{proof}

\subsection{Independent local Fourier decoding}

The equation response rule uses only the first message in
\eqref{snd:messages}.  On good advice it selects the fixed certificate
and samples $a_U$ uniformly from \eqref{snd:answer-list}. On other messages
it returns any valid answer.

The projected response rule uses only its own message.  Put $K_A=\ker A$
and choose a representative $M_0:L_O\to K$ satisfying $AM_0=S_O$ by
a fixed rule.  Such a representative exists on every input generated
by the experiment.  Its row fiber is
$M_0+X$, where $X=\Hom(L_O,K_A)$.  Sample a uniform character
$\sigma\in K^*$ and form
\[
 f_\sigma(N)=(-1)^{\sigma(F_O(M_0+N,T_O))},\qquad N\in X.
\]
Sample $\Phi\in X^*$ with probability $|\widehat f_\sigma(\Phi)|^2$,
using all frequencies. Parseval makes these probabilities sum to one.
The trace pairing identifies a frequency with a map
$\Phi:K_A\to L_O$ by
\[
 \chi_\Phi(N)=(-1)^{\operatorname{Tr}(\Phi N)}.
\]
Here $\operatorname{Tr}$ is the sum of the diagonal entries over $\F$.
Thus $\Phi(h)$ is a vector in $L_O$ for every $h\in K_A$.
If $\sigma|_{K_A}=0$, return any valid answer. Otherwise choose $h\in K_A$
with $\sigma(h)=1$ by a fixed rule using only $(A,\sigma)$, and return
$a_O=\Phi(h)$.  The two provers use independent private random tapes.
In particular, this rule never samples from a subspace selected by the
other prover's hidden certificate.

Elboim's decoder~\cite[Section 4.2]{elboim} also transfers a
constant-output certificate and samples Fourier information using only
the projected message. The rule here uses an output character and the
complete Fourier distribution on the row fiber, without receiving the
other side's certificate.

Folding implies, for every $h\in K_A$,
$f_\sigma(N+he_0^\top)=(-1)^{\sigma(h)}f_\sigma(N)$.
Changing variables in the Fourier coefficient shows that
\begin{equation}\label{snd:folded-frequencies}
 \widehat f_\sigma(\Phi)\ne0
 \quad\Longrightarrow\quad e_0^\top\Phi=\sigma|_{K_A}.
\end{equation}
Thus the projected answer is valid. This identity also reduces the
number of frequencies needed in the next estimate.

\begin{lemma}[Agreement from independent local decoding]\label{snd:fourier-decode}
Conditional on $D$, the two rules satisfy
\[
 \Prob[\bar\pi a_U=a_O\mid D]\ge
 8p_D(q_D-\alpha/4).
\]
\end{lemma}
\begin{proof}
We need only consider $p_D>0$ and $q_D>\alpha/4$.
Write $Z'=\bar\pi Z$, $z=\dim Z'$, $h_A=\dim K_A$ and
$\tau_A=2^{-h_A}<\alpha/8$. The homogeneous coordinate is preserved by
$\bar\pi$, so it is nonzero on $Z'$ and $1\le z\le r_s-d$.
The transferred conditions fix $N|_{Z'}$ to a consistent linear map.
Restriction from $X$ onto $\Hom(Z',K_A)$ is surjective, so
$p_D=2^{-h_A z}$.

Choose any $N_*$ on this slice and put
\[
 C_\sigma=\E[f_\sigma(N)\mid N|_{Z'}=N_*|_{Z'}].
\]
Character orthogonality gives $\E_\sigma(-1)^{\sigma(u)}C_\sigma=q_D$.
Exactly a fraction $\tau_A$ of the characters restrict trivially to $K_A$.
Since $|C_\sigma|\le1$,
\[
 \E_\sigma\one_{\sigma|_{K_A}\ne0}|C_\sigma|\ge q_D-\tau_A.
\]
In a basis of $L_O$ extending one of $Z'$, averaging the free columns
of $N$ kills exactly the characters whose image is not contained in
$Z'$. Hence
\[
 C_\sigma=\sum_{\Phi\in\Hom(K_A,Z')}
 \widehat f_\sigma(\Phi)(-1)^{\operatorname{Tr}(\Phi N_*)}.
\]
By \eqref{snd:folded-frequencies} at most $2^{h_A(z-1)}=\tau_A/p_D$ terms
can be nonzero. Indeed, prescribing the homogeneous component leaves
$z-1$ free coordinates for the image of each basis vector of $K_A$.
Cauchy--Schwarz on this sum and then on the character average gives
\[
 \begin{aligned}
 \Prob[\sigma|_{K_A}\ne0,\ \operatorname{im}\Phi\subseteq Z'\mid D]
 &\ge \frac{p_D}{\tau_A}\E_\sigma
           \one_{\sigma|_{K_A}\ne0}|C_\sigma|^2\\
 &\ge p_D(q_D-\tau_A)^2/\tau_A.
 \end{aligned}
\]

On the displayed event the projected answer lies in
$Z'\cap\{z':e_0^\top z'=1\}=\bar\pi\mathcal A$.
The equation answer maps uniformly onto this set, since all its points
have the same number of preimages in $\mathcal A$. The private choices
are independent given $D$, so the conditional probability of matching
is $2^{1-z}$. This factor combines with the frequency bound because
$\dim K_A\ge\ell-d$ and $z\le r_s-d$. In particular,
\[
 \frac{2^{1-z}}{\tau_A}\ge2^{1+\ell-r_s}>\frac{16}{\alpha},
 \qquad
 (q_D-\tau_A)^2\ge(q_D-\alpha/8)^2\ge\frac{\alpha}{2}(q_D-\alpha/4).
\]
The last inequality leaves the square $(q_D-3\alpha/8)^2$.
Multiplying gives the claimed agreement bound.
\end{proof}

\begin{proposition}[A fixed decoding lower bound]\label{snd:advice-decoding}
For square $k=t^2$ with $t\ge2$ and the fixed rate
\eqref{snd:b0}, any family satisfying \eqref{vrf:folding} and \eqref{vrf:sharing},
with latent test acceptance at least $\delta_0/2$, supplies local advice
strategies with agreement on the whole answer at least $\gamma$ in \eqref{snd:constants}.
\end{proposition}
\begin{proof}
Average Lemma~\ref{snd:fourier-decode} and apply
\eqref{snd:score-bound}. Keeping the slice probability $p_D$ in both
estimates avoids a second loss from the size of the slice.
The bound is independent of the parity instance and family.
Fixing the private random choices also gives deterministic strategies
with at least this success probability.
\end{proof}

\section{Clean coordinates and the matrix-game gap}
\label{snd:clean-section}

We now bound agreement using the ordinary equation--variable game.
If the parity optimum $\operatorname{OPT}(E)$ is at most $3/5$, then
the game value is at most $13/15$
by \eqref{vrf:ordinary-gap}. The repetition theorem,
Theorem~\ref{input:repetition}, bounds its $j$-fold product value by
$(1-1/900)^j$. To apply it, we must reconstruct each response rule
from that side's own questions on the selected coordinates.

\begin{lemma}[Repetition on clean coordinates]\label{snd:clean}
On such a NO parity instance, every pair of local randomized strategies
in the advice experiment \eqref{snd:messages} has full agreement at most
\begin{equation}\label{snd:clean-bound}
 \left(1-\frac{\beta2^{-\dim W-r_s}}{900}\right)^k
 \le\exp\left(-\frac{\beta k\,2^{-\dim W-r_s}}{900}\right).
\end{equation}
\end{lemma}
\begin{proof}
Fix the strategies and condition first on $A$.  Combine the visible
maps into
\[
 D_O=(T_O,S_O):L_O\longrightarrow E_A,
 \qquad E_A=W\oplus\operatorname{im}A.
\]
Its intercept $c_O$ and its block slope columns are independent uniform
elements of $E_A$, conditional on the questions and the block projection
choices.  This follows because the corresponding $T_O$ and $M_O$ columns
are independent uniform vectors and $A$ sends a uniform vector of $K$
to a uniform vector of its image.  Their law depends only on whether a
block is an equation or singleton, not on its IDs, selected position,
or right-hand side.

Call a coordinate \emph{clean} when it is a singleton and its single
slope $d_i\in E_A$ is zero.  The clean indicators, conditional on $A$,
are independent with probability
\[
 p_A=\beta/|E_A|=\beta2^{-\dim W-\rank A}.
\]
More precisely, for every equation occurrence $e$ and position $j$,
\[
 \Prob[e_i=e,\ i\text{ clean at position }j\mid A]
 =\omega_e\frac{\beta}{3|E_A|}.
\]
Thus a clean coordinate retains exactly the ordinary equation--variable
question law.  Let $I$ be the clean set.  Fix the data $\mathcal D_{\rm out}$ consisting
of $A,I,c_O$ and, for each $i\notin I$, the original equation, its
retained or projected type, its selected position if projected, and all its
advice slope columns.  These data include no responses, private randomness, certificate
choice, or condition of agreement.

For any fixed $\mathcal D_{\rm out}$ of positive probability, the constraint occurrences
$(e_i,j_i)$, $i\in I$, are independent samples from the ordinary
equation--variable game. Each occurrence gives $e_i$ to one player and
$v_{e_i,j_i}$ to the other. The position $j_i$ may be hidden even
given both questions, since the same variable can occur twice in an
equation. Coordinate data were independent conditional
on $A$, and conditioning a coordinate to be clean does not bias its
equation or selected position.  The frozen outside data and independent
intercept impose no additional constraint.

We verify that each side can reconstruct its original advice input
using only its own clean questions and the fixed $\mathcal D_{\rm out}$.
For an equation $x+y+z=b_e$, its valid homogeneous coordinates have
$z=b_et_0+x+y$.  Pulling back a singleton slope $d_i$ therefore gives
two equation slopes $(d_i,0)$, $(0,d_i)$, or $(d_i,d_i)$ at positions
one, two, or three.  Only the third adds $b_ed_i$ to the intercept.
Consequently
\[
 c_U=c_O+\sum_{i\text{ a third-position singleton}}b_{e_i}d_i.
\]
On a clean coordinate every one of these slopes and its intercept
contribution is zero.

The equation side receives its clean equation occurrences.  Together
with $\mathcal D_{\rm out}$ they specify the whole tuple $U$.  Both slopes in every clean
block of the pulled-back advice are zero. The data $\mathcal D_{\rm out}$ specify all other coefficients
and $c_U$.  This reconstructs $T_O\bar\pi,S_O\bar\pi$ without using a
clean selected position or variable question.  The variable side receives
the clean variable IDs.  Together with $\mathcal D_{\rm out}$ they specify $O$.  Its clean
singleton slopes are zero, and $\mathcal D_{\rm out}$ supplies the remaining slopes and
$c_O$, reconstructing $T_O,S_O$ without any clean equation.  The original
local response rules can now be applied to these reconstructed inputs.
The equation player supplies a bit for each of the three positions,
including repeated variable IDs. The acceptance test uses the bit at the
sampled position. Repeated IDs in different slots also retain separate
answer coordinates.

For each fixed $\mathcal D_{\rm out}$ these reconstructions define ordinary product-game
strategies on the slots $I$.  The equation outputs are satisfying triples
because the original homogeneous answers are valid.  Full advice agreement
implies acceptance in every clean slot.  If $I$ is empty use the bound one.
For nonempty $I$ the repetition theorem gives
\[
 \Prob[\bar\pi a_U=a_O\mid\mathcal D_{\rm out}]\le(1-1/900)^{|I|}.
\]
The auxiliary strategies use the fixed data $\mathcal D_{\rm out}$ as constants.

Conditional on $A$, $|I|$ is binomial with parameters $k,p_A$.
Averaging the last bound over $\mathcal D_{\rm out}$ and then $A$ gives
\[
 \Prob[\bar\pi a_U=a_O]
 \le\E_A(1-p_A/900)^k
 \le\left(1-\frac{\beta2^{-\dim W-r_s}}{900}\right)^k,
\]
since $\rank A\le r_s$.  The exponential inequality proves
\eqref{snd:clean-bound}.
\end{proof}

The zero slopes let each side reconstruct its own message, which is
why ordinary repetition applies despite correlated advice. The advice
and clean-coordinate method is due to Khot--Minzer--Safra
\cite{kmsadvice}. We check it for the exact affine messages used here.

We can now select a single tuple length.  Put
\begin{equation}\label{snd:c-clean}
 c_{\mathrm{cl}}=2^{-\dim W-r_s}/900.
\end{equation}
Choose any integer $t_*\ge2$ satisfying the exact rational test
\begin{equation}\label{snd:t0}
 (1-c_{\mathrm{cl}}b_0/t_*)^{t_*^2}<\gamma,
 \qquad k=t_*^2,\quad\beta=b_0/t_*.
\end{equation}
This is a finite effective condition using only rational arithmetic.
Such $t_*$ exists and depends solely on the fixed parameters, because
the left side is at most $e^{-c_{\mathrm{cl}}b_0t_*}$.
For a conservative explicit sufficient condition one may use
$c_{\mathrm{cl}}b_0t_*>1/\gamma$, since
$e^{-x}\le(1+x)^{-1}$.

\begin{proposition}[Fixed matrix-game gap]\label{snd:matrix-gap}
Fix $p,\delta_0$, the latent and slice data, and the parameters above.
The weighted matrix game of \eqref{vrf:matrix-test} satisfies
\[
 \operatorname{OPT}(E)\ge1-\xi
 \ \Longrightarrow\ \operatorname{val}(H)\ge1-k\xi-p/2,
 \qquad
 \operatorname{OPT}(E)\le3/5
 \ \Longrightarrow\ \operatorname{val}(H)\le\delta_0/2.
\]
The fixed integer $k$ and every other auxiliary quantity are independent
of $E$ and $\xi$.  All finite sampling weights remain rational.
\end{proposition}
\begin{proof}
The YES inequality is Lemma~\ref{vrf:complete}.  For a NO instance suppose a labeling had table-test
acceptance at least $\delta_0/2$.  Its table responses satisfy \eqref{vrf:folding} and \eqref{vrf:sharing}.
Proposition~\ref{snd:advice-decoding} supplies local strategies with
agreement at least $\gamma$.  Lemma~\ref{snd:clean} and
\eqref{snd:t0} bound every such pair's agreement strictly below
$\gamma$, a contradiction.  Hence no labeling has acceptance at
least $\delta_0/2$, proving the stated conservative bound.
The parameters were fixed before choosing the parity completeness error
$\xi$. Tuple weights are products of rational occurrence weights.
The latent law, the row-map probabilities and $\beta$ are rational.
The remaining draws are uniform on finite sets conditional on their
parameters.
\end{proof}

%% file: source/components/completion.tex
\section{The explicit unweighted reduction}\label{sec:completion}

Proposition~\ref{snd:matrix-gap} gives the required soundness
for the weighted game. We first make the game bipartite without
changing its value, then remove weights and repeated edges at a
small additive cost.

\subsection{An exact bipartite double cover}

Take two copies of the vertices of $H$. Each sampled constraint goes
from the first endpoint on the left to the second endpoint on the right,
with its original weight and translation. This separates the endpoints
even of a loop. Allow the copies to use completely different labelings.

\begin{lemma}\label{lem:exact-double}
The resulting bipartite game has value exactly $\operatorname{val}(H)$.
\end{lemma}
\begin{proof}
Condition on the tuple $U$, the perturbation $a$ and the coset of
$P$ modulo $\{a l:l\in L_U^*\}$. Then $P$ and $P+a l$ are independent
uniform tables on this coset. Indeed $a l$ is uniform on the indicated
subspace even when $a=0$. Write $b,c$ for the distributions of the
restored responses on this coset under the two labelings. Conditional
acceptance is
\[
 \langle b,c\rangle\le\tfrac12(\|b\|_2^2+\|c\|_2^2).
\]
After averaging, the two squared norms give the original acceptance
probabilities of the respective labelings, each at most
$\operatorname{val}(H)$. Copying an optimal labeling to both sides
attains equality.
\end{proof}

\subsection{Removing weights and parallel constraints}

\begin{lemma}[Simple unweighted realization]\label{full:rounding}
Let $G$ be a loopless permutation game with $h$ rationally weighted
constraint occurrences of total weight one. For rational $0<\tau<1$,
a deterministic algorithm constructs a simple unweighted game $B$
on the same alphabet with
\[
 \big|\operatorname{val}(B)-\operatorname{val}(G)\big|\le\tau.
\]
It preserves bipartiteness and translation constraints when present.
For fixed $\tau$, it uses $O_\tau(h^2\log^2(h+2))$ edges and takes
polynomial time in the explicit input size. The error is independent
of the alphabet size.
\end{lemma}

The proof in Appendix~\ref{app:rounding} replaces each vertex by a
cloud. An explicit family of disjoint bipartite graphs between clouds
represents the different constraint occurrences. Each graph approximates
independent sampling well enough to round an arbitrary labeling of the
clouds back to the original vertices.

Proposition~\ref{prop:disjoint} gives an alternative with
$O_\tau(h^2)$ edges. Both constructions have error independent of
the label set. The simpler construction suffices for the theorem.

\subsection{Parameters and proof of the theorem}

Fix rationals $0<\varepsilon_0\le\varepsilon$ and $0<\delta_0\le\delta$.
Choose
\begin{equation}\label{full:eq-budgets}
 p=\varepsilon_0(2-\varepsilon_0),\qquad
 \tau=\min\{\varepsilon_0^2/4,\delta_0/2\}.
\end{equation}
Use the rank test of \eqref{eq:quantitative-latent-parameters} to set
\begin{equation}\label{full:eq-repeat-select}
 \rho=r_s+1,\qquad 2^{-r_s}<\delta_0/2,\quad U_\rho(p)\le\delta_0/4.
\end{equation}
Choose the output dimension $\ell$ by \eqref{full:eq-inverse-select}
and the latent data by Theorem~\ref{thm:quantitative-latent}.
The decoding constants then fix the tuple length $k$ as detailed
in Appendix~\ref{app:parameters}. Finally choose a rational
$0<\xi<\min\{1/10,\varepsilon_0^2/(4k)\}$.

\begin{proof}[Proof of Theorem~\ref{full:main}]
Apply the parity gap to the input formula and construct $H$.
Proposition~\ref{snd:matrix-gap} gives
\[
 \operatorname{val}(H)\ge 1-k\xi-p/2\quad\text{in the YES case},
 \qquad
 \operatorname{val}(H)\le\delta_0/2\quad\text{in the NO case}.
\]
Take the bipartite double cover and apply Lemma~\ref{full:rounding}.
The final YES loss is at most $k\xi+p/2+\tau\le\varepsilon_0$,
and the NO value is at most $\delta_0/2+\tau\le\delta_0$.
All constraints remain translations on the same $K=\F^\ell$.
Appendix~\ref{app:final-encoding} verifies the polynomial encoding
and running time.
\end{proof}

In particular, taking $\varepsilon_0,\delta_0$ within a factor two
of the targets gives
\[
 r_s=O\big(\varepsilon^{-3}\log(1/\delta)\big),\qquad
 \ell=O\big(\varepsilon^{-6}\log^2(1/\delta)\big).
\]
Indeed $p=\Theta(\varepsilon)$, so Theorem~\ref{thm:quantitative-latent} gives the first bound.
Since $2^{-r_s}<\delta_0/2$, the logarithmic term in
\eqref{full:eq-inverse-select} is $O(r_s)$, leaving $\ell=O(r_s^2)$.
This bounds the number of bits in a label. The degree of the
polynomial-time reduction may still be very large.

%% file: source/components/maxcut_corollary.tex
\section{Optimal MaxCut hardness as a consequence}\label{sec:maxcut}

The established reduction of Khot--Kindler--Mossel--O'Donnell
\cite{kkmo}, using Majority Is Stablest \cite{moo}, converts the
Unique Games theorem into the following consequence.

\begin{corollary}[Optimal MaxCut hardness]\label{mc:optimal}
Define
\[
 \alpha_{\mathrm{GW}}
 =\min_{-1<\rho_{\rm cut}<0}\frac{\arccos(\rho_{\rm cut})/\pi}{(1-\rho_{\rm cut})/2}
 \approx0.878567.
\]
For every fixed $\alpha_{\mathrm{GW}}<\alpha\le1$, approximating
MaxCut within factor $\alpha$ is NP-hard, including for simple
unweighted graphs.
\end{corollary}

Appendix~\ref{app:maxcut} adapts the KKMO argument to unequal left
degrees and proves the gap for simple unweighted graphs.
The threshold matches the algorithm of Goemans and Williamson \cite{gw}.
The implication from UGC is classical. These additional inputs are used
only for this corollary.

OpenAI's companion paper \cite{openai-maxcut} gives a separate direct
proof. Here we use the graph construction of Lemma~\ref{full:rounding}
for both the Unique Games instance and the MaxCut consequence.

%% file: source/components/latent_construction.tex
\section{The nonlinear latent alphabet}\label{sec:latent-construction}

This appendix supplies the construction used in Theorem~\ref{thm:quantitative-latent},
reconstructing the latent construction of
OpenAI~\cite[Section 3]{openai}. All vector spaces, linear maps, and duals are
over $\mathbb F_2$, except where a larger finite field is named. Under the
same additive perturbation, an equivariant nonlinear output changes rarely, while linear observations of sufficiently high rank on $K$ detect it with
probability at least $1-\delta_0/4$. The rank threshold is chosen before the output dimension.

We bound the probability of rank loss for a typical domain of
observations and propagate this bound down a random path in the tree.

\subsection{An elementary polynomial bound}\label{app:polynomial}

The elementary polynomial zero bound used below says that a nonzero
polynomial of total degree $D$ in independent uniform variables from a field
of size $q$ vanishes with probability at most $D/q$.
For one variable this is the root bound. Inductively, write the polynomial
in the last variable, with highest exponent $j$ and nonzero leading
coefficient of degree at most $D-j$. Outside the zero set of that coefficient,
there are at most $j$ roots in the last variable. The induction hypothesis
therefore bounds the failure probability by $(D-j)/q+j/q$.

\subsection{A quadratic block}

Fix $F=\mathbb F_{2^d}$, write $q=2^d$, and let
$X=B=F^3$, regarded as binary spaces of dimension $b=3d$.
We identify each binary dual with $F^3$ through the trace pairing.
The vector $z$ represents $y\mapsto\operatorname{Tr}_{F/\mathbb F_2}(z\cdot y)$.
Write $\operatorname{Tr}$ for this trace. The pairing is nondegenerate
because the trace polynomial is nonzero and has degree less than $q$, so some
element has nonzero trace, and multiplication by any nonzero field element
is a bijection. We also use
\begin{equation}\label{eq:latent-trace-square}
 \operatorname{Tr}(t^2c)=\operatorname{Tr}(t\sqrt c).
\end{equation}
Indeed $\operatorname{Tr}(u^2)=\operatorname{Tr}(u)$, and squaring is a
bijection of $F$.

Define
\[
 \begin{aligned}
 Q(x)&=(x_2x_3,x_1x_3,x_1x_2),\qquad
 C_{\rm blk}(x,y)=y+Q(x),\\
 D(x,a)&=Q(x+a)+Q(x)+Q(a).
 \end{aligned}
\]
For a field line $A=Fv\le F^3$, with $v\ne0$, set
\begin{equation}\label{eq:latent-update-space}
 D_A=\{w\in B:v\cdot w=0\},\qquad
 U_A=\{(a,Q(a)+w):a\in A,\ w\in D_A\}\le X\oplus B.
\end{equation}
These definitions do not depend on the chosen generator of $A$.

\begin{lemma}[Update spaces]\label{lem:latent-block-spaces}
Each $U_A$ is a binary subspace of dimension $b$. We have
$D(x,a)\in D_A$ when $a\in A$, and $D(a,a')=0$ when $a,a'\in A$.
The trace annihilator of $D_A$ is $A$. The spaces $U_A$, over all field
lines, span $X\oplus B$.
\end{lemma}
\begin{proof}
The coordinates of $D(x,a)$ are
\[
 x_2a_3+a_2x_3,\qquad x_1a_3+a_1x_3,\qquad x_1a_2+a_1x_2.
\]
If $a=tv$, each summand in $v\cdot D(x,a)$ occurs twice, so the sum is
zero. If also $x\in A$, every coordinate of $D(x,a)$ is zero.
Consequently $Q|_A$ is binary additive, and
$(a,w)\mapsto(a,Q(a)+w)$ is a binary linear isomorphism
$A\oplus D_A\to U_A$. Its dimension is $d+2d=b$.

Every trace character in $A$ annihilates $D_A$. The annihilator has
dimension $b-2d=d$, so these characters exhaust it. For the coordinate
line $Fe_i$, $Q(te_i)=0$, and $U_{Fe_i}$ contains both $(te_i,0)$ and
$\{0\}\oplus D_{Fe_i}$. The three coordinate lines span $X$, and their
vertical hyperplanes span $B$, proving the last assertion.
\end{proof}

There are $q^2+q+1$ field lines in $F^3$. Put
\begin{equation}\label{eq:latent-theta}
 \theta=(q^2+q+1)^{-1}.
\end{equation}

\begin{lemma}[Nonlinear block response]\label{lem:latent-block-response}
For any fixed line $A$, independent uniform $(x,y)\in X\oplus B$ and
$\zeta\in U_A\setminus\{0\}$ satisfy
\[
 \Prob[C_{\rm blk}((x,y)+\zeta)\ne C_{\rm blk}(x,y)]=1-\theta.
\]
Given a change, the output difference is uniform on $D_A\setminus\{0\}$.
\end{lemma}
\begin{proof}
First sample $\zeta$ uniformly from all of $U_A$, writing it as
$(a,Q(a)+w)$ with independent uniform $a\in A$ and $w\in D_A$.
The output difference is $w+D(x,a)$. For every fixed $x,a$ this is
uniform in $D_A$, hence is nonzero with probability $1-q^{-2}$.
The zero update has probability $q^{-3}$ and never changes the output.
Conditioning it away gives
\[
 \frac{1-q^{-2}}{1-q^{-3}}
 =\frac{q(q+1)}{q^2+q+1}=1-\theta.
\]
The conditioning preserves the relative probabilities of all nonzero
output differences.
\end{proof}

\subsection{Linear observations and generic domains}

Let $S\le B^*$, identified with a binary subspace of $F^3$. A linear
extension of each $z\in S$ to $X\oplus B$ has the form $(\gamma_z,z)$,
where $\gamma:S\to X^*$ is binary linear. Under the trace pairing write
$\gamma_z(x)=\operatorname{Tr}(g(z)\cdot x)$ for a binary linear
$g:S\to F^3$.

\begin{lemma}[Kernel criterion]\label{lem:latent-block-kernel}
For $z\in S\setminus\{0\}$, the restriction of $(\gamma_z,z)$ to $U_A$
vanishes exactly when
\begin{equation}\label{eq:latent-alignment}
 A=Fz\quad\text{and}\quad z\cdot g(z)=\sqrt{z_1z_2z_3}.
\end{equation}
\end{lemma}
\begin{proof}
Vanishing on $\{0\}\oplus D_A$ requires $z\in A$ by
Lemma~\ref{lem:latent-block-spaces}, hence $A=Fz$. On $(tz,Q(tz))$ the
functional is
\[
 \operatorname{Tr}\bigl(tg(z)\cdot z+t^2z_1z_2z_3\bigr).
\]
Each of the three summands of $z\cdot Q(tz)$ equals $t^2z_1z_2z_3$,
so their sum is $t^2z_1z_2z_3$ in characteristic two. By \eqref{eq:latent-trace-square} and
nondegeneracy, the displayed expression vanishes for every $t\in F$
exactly when the second condition in \eqref{eq:latent-alignment} holds.
The vertical part already vanishes, so these conditions are also sufficient.
\end{proof}

Write $r=\dim S$ for the binary rank. A point $z\ne0$ is \emph{aligned}
by $g$ if it satisfies the scalar equality in
\eqref{eq:latent-alignment}. Let
\[
 E_A(S,g)=\{(\gamma_z,z)|_{U_A}:z\in S\}\le U_A^*,\qquad
 k_A=r-\dim E_A(S,g).
\]
By Lemma~\ref{lem:latent-block-kernel}, the kernel on line $A$ consists
of zero and the aligned points in $S\cap A$. Thus for a uniform line $A$,
\begin{equation}\label{eq:latent-arbitrary-loss}
 \Prob_A[k_A>0]\le(2^r-1)\theta.
\end{equation}
Call $S$ \emph{generic} if distinct nonzero points lie on distinct
field lines and every binary linear $g:S\to F^3$ aligns at most $3r$
nonzero points. On a generic domain $k_A\le1$ and
$\Prob_A[k_A>0]\le3r\theta$ for every $g$.

\subsection{How often a domain is generic}

The next algebraic argument is the part that makes genericity uniform over
all extension maps. For a nonzero binary input $t\in\mathbb F_2^r$, put
$z_i(t)=\sum_{j=1}^r x_{ij}t_j$.

\begin{lemma}[Polynomial obstruction to too many alignments]
\label{lem:generic-polynomial}
For $r\ge2$, fix a set $E\subset\mathbb F_2^r\setminus\{0\}$ of size
$3r+1$.
There is a nonzero polynomial $P_E$ in the $3r$ variables $x_{ij}$,
over $\mathbb F_2$, of degree at most $6r+3$, which vanishes whenever
the binary parametrization $t\mapsto z(t)$ is injective and some binary
linear $g$ aligns with all the points $z(t)$ for $t\in E$.
Consequently, on uniform independent specialization $x_{ij}\in F$, this
event has probability at most $(6r+3)/q$.
\end{lemma}
\begin{proof}
Work first over the rational function field
$L=\mathbb F_2(x_{ij})$ and an algebraic closure $\overline L$.
Form the $E$-by-$3r$ matrix and appended vector
\[
 M_{t,(i,j)}=t_jz_i(t),\qquad
 c_t=\sqrt{z_1(t)z_2(t)z_3(t)}.
\]
On an injective binary parametrization, choosing a binary linear $g$ is
equivalent to choosing its $r$ basis values in $F^3$. Alignment on $E$
therefore requires $c$ to belong to the column span of $M$.

We show that column membership fails even over $\overline L$. The elements
\[
 \sqrt{x_{1j}x_{2k}x_{3l}},\qquad 1\le j,k,l\le r,
\]
are independent over $L$. To see this, clear denominators in a putative
dependence and express it as a polynomial in the independent variables
$\sqrt{x_{ij}}$. Its terms have distinct parity vectors, while each
coefficient polynomial in the $x_{ij}$ has even exponents in these square
roots. Terms with different parity vectors cannot cancel.

Expanding $c$ in those independent elements gives coefficient vectors
$v_{jkl}=(t_jt_kt_l)_{t\in E}\in L^E$. If $c\in\operatorname{col}_{\overline L}M$,
every row vector over $L$ annihilating $M$ would annihilate $c$.
Independence over $L$ then forces it to annihilate every $v_{jkl}$.
Double annihilation over $L$ implies that every $v_{jkl}$ belongs to
$\operatorname{col}_L M$.

Let $V_h\le L^E$ be the span of the evaluations of positive-degree
monomials of degree at most $h$ in the binary coordinates $t_j$.
Repeated indices among $j,k,l$ supply all degrees one and two as well
as three, because $t_j^2=t_j$ on binary points. Thus
\[
 V_3\subseteq\operatorname{col}_L M\subseteq V_2\subseteq V_3.
\]
These spaces must be equal. Multiplication by any coordinate $t_j$ sends
$V_2$ into $V_3$, hence preserves this common space. Since the space
contains every coordinate function, it contains all positive-degree
monomials. For each nonzero binary point $t^0\in E$, its indicator
polynomial
\[
 \prod_{j:t^0_j=1}t_j\prod_{j:t^0_j=0}(1+t_j)
\]
has no constant monomial and restricts to its point indicator on $E$.
The common space is therefore all of $L^E$. This is impossible because
$\rank_L M\le3r<|E|$.

Let $h=\operatorname{rank}_L M$. Squaring every entry preserves
matrix rank and removes the square roots. The matrix $M^{[2]}$ has polynomial entries
of degree two and $c^{[2]}$ has entries $z_1(t)z_2(t)z_3(t)$ of degree three.
The augmented matrix has a nonzero minor of size $h+1$, using its appended
column. Take this minor as $P_E$. Since there are $3r+1$ rows,
$h+1\le3r+1$. Its degree is therefore at most $2h+3\le6r+3$.
Every unaugmented minor of size $h+1$ is identically zero, so finite-field
specialization cannot increase the unaugmented rank beyond $h$.
Column membership after specialization consequently forces $P_E=0$.
The polynomial bound in Appendix~\ref{app:polynomial} now applies.
\end{proof}

\begin{lemma}[A quantitative genericity bound]\label{lem:quantitative-genericity}
Let $R\ge4$ and $d\ge3R^2+8R$. At every rank $0\le r\le R$, the
probability that a uniform binary rank-$r$ subspace of $F^3$ is
nongeneric is at most
\begin{equation}\label{eq:quantitative-genericity}
 \delta_R=2^{1-6R^2-14R}+2(6R+3)2^{-7R}\le 2^{-4R}/2.
\end{equation}
\end{lemma}
\begin{proof}
Ranks zero and one are automatic. For $r\ge2$, parametrize the domain
by $r$ independent uniform vectors of $F^3$. Each nonzero binary input
has uniform image, so noninjectivity has probability at most
$(2^r-1)q^{-3}\le1/2$. Conditional on injectivity the image subspace
is uniform, because every binary rank-$r$ space has the same number of
ordered bases. Two distinct nonzero binary inputs are linearly
independent also over $F$, so their images are independent uniform
vectors of $F^3$. For any fixed pair, field dependence has probability
$q^{-3}+(1-q^{-3})q^{-2}\le q^{-3}+q^{-2}$.

Failure of the alignment bound supplies a subset of $3r+1$ nonzero
inputs to which Lemma~\ref{lem:generic-polynomial} applies. A union
bound over pairs and subsets, followed by conditioning on injectivity,
gives a failure probability at most
\[
 2\left[\frac{(2^r-1)^2}{q^2}
       +\frac{6r+3}{q}\binom{2^r-1}{3r+1}\right].
\]
Here the binomial coefficient vanishes if the subset cannot exist.
Bounding it by $2^{R(3R+1)}$ and substituting the lower bound on $d$
gives $\delta_R$. Each summand in $\delta_R$ is at most $2^{-4R}/4$,
since $8(6R+3)\le2^{3R}$ for $R\ge4$.
\end{proof}

\subsection{Concatenation with explicit output shifts}

We first keep the output $B$ fixed. Recursively construct binary spaces
$P_t$, shift subspaces $R_t\le P_t$, linear surjections
$\lambda_t:R_t\to B$, and maps $C_t:P_t\to B$ satisfying
\begin{equation}\label{eq:latent-shift-action}
 C_t(u+h)=C_t(u)+\lambda_t(h)\qquad(h\in R_t).
\end{equation}
At height zero take $P_0=R_0=B$ and $C_0=\lambda_0=\operatorname{id}$.
For each field line $A$, fix a nonempty finite list $\mathcal J_A$ of
binary linear isomorphisms $J:B\to U_A$, called orientations. The lists
may have different lengths, and repeated entries count separately.
Use the same lists at every node. Let $\mathcal I$ index all pairs
$(A,J)$ with $J$ in the list for $A$. Put
\begin{align}
 P_t&=\prod_{(A,J)\in\mathcal I}P_{t-1},\nonumber\\
 (x,y)&=\sum_{(A,J)\in\mathcal I}J C_{t-1}(u_{AJ}),\qquad
 C_t(u)=C_{\rm blk}(x,y),\label{eq:latent-parent-map}\\
 R_t&=\left\{(h_{AJ})\in\prod_{(A,J)\in\mathcal I}R_{t-1}:
 \sum_{(A,J)\in\mathcal I}J\lambda_{t-1}(h_{AJ})\in\{0\}\oplus B\right\}.
 \label{eq:latent-parent-shifts}
\end{align}
If the sum in \eqref{eq:latent-parent-shifts} is $(0,k)$, define
$\lambda_t(h)=k$.
The aggregate map from the child translations to $X\oplus B$ is onto by
Lemma~\ref{lem:latent-block-spaces}. Thus $\lambda_t$ is onto and the
shift identity follows inductively. An equivariant map with all output
translations sends uniform input to uniform output, so each $C_t$ has
uniform $B$-valued output on uniform input.

Define additive noise $\xi_0$ to be uniform in $B$. At height $t>0$,
choose a uniform field line $A$ and then a uniform entry $J$ of
$\mathcal J_A$. Insert an independent copy of $\xi_{t-1}$ in that child,
with zeros in the other children. Thus the noise adds an independent
uniform symbol of $B$ to a single leaf. The distribution on leaves is
uniform when all lists have the same length.

\begin{lemma}[Exact nonlinear recursion]\label{lem:latent-noise-recursion}
For independent uniform $u\in P_t$ and noise $\xi_t$,
\begin{equation}\label{eq:latent-noise-exact}
 p_t:=\Prob[C_t(u+\xi_t)\ne C_t(u)]
 =(1-q^{-3})(1-\theta)^t.
\end{equation}
Conditional on a change, the output difference is uniform on
$B\setminus\{0\}$ for every choice of the lists.
\end{lemma}
\begin{proof}
At height zero the difference is uniform in $B$, which gives both
claims.
At the next height condition on the selected child and write $\Delta$
for its output difference. Its distribution is independent of the selected
index, since all child functions and inner noise laws are identical.

For a fixed child perturbation $a$, the difference
$C_{t-1}(u+a)+C_{t-1}(u)$ is invariant under every shift in $R_{t-1}$,
while the initial output is translated by $\lambda_{t-1}(h)$.
The initial output is therefore uniform even conditional on both this
difference and the perturbation. The remaining initial child outputs are
independent uniform elements of $B$. The aggregate map is onto, so the
parent's initial aggregate is uniform conditional on $(A,J,\Delta)$.
In particular it is independent of the aggregate update $J\Delta$.

By induction, conditional on $\Delta\ne0$ and on the selected child,
$\Delta$ is uniform on $B\setminus\{0\}$. Even for this fixed $J$,
the update $J\Delta$ is uniform on $U_A\setminus\{0\}$.
Lemma~\ref{lem:latent-block-response} gives conditional parent change
probability $1-\theta$. When $\Delta=0$, the parent is unchanged.
Hence $p_t=(1-\theta)p_{t-1}$. Given a parent change, $A$ is still
uniform and the difference is uniform on $D_A\setminus\{0\}$ for this
$A$. Each nonzero $w\in B$ lies in exactly $q+1$ such planes, one for
each field line in $w^\perp$. Thus the mixture is uniform on the
nonzero elements of $B$, completing the induction.
\end{proof}

\subsection{Every linear lift has one common extension}

A \emph{lift} with domain $S\le B^*$ on $P_t$ is a binary linear map
$z\mapsto\psi_z\in P_t^*$ satisfying
\begin{equation}\label{eq:latent-lift-definition}
 \psi_z|_{R_t}=z\circ\lambda_t.
\end{equation}
It is \emph{full} when $S=B^*$.

\begin{lemma}[Common extension at a parent]\label{lem:latent-common-extension}
For any lift on $P_t$, $t\ge1$, its restriction to each child's shift
space factors through $\lambda_{t-1}$. The resulting child-output
characters are
\begin{equation}\label{eq:latent-child-character}
 \phi_{AJ}(z)=J^*((\gamma_z,z)|_{U_A}),
\end{equation}
for one binary linear map $\gamma:S\to X^*$ shared by all children.
\end{lemma}
\begin{proof}
A child shift in $\ker\lambda_{t-1}$, supported on that one child,
is a parent shift with translation zero. Every $\psi_z$ vanishes on it,
which proves factorization through the child output.

Let $T=\prod_{(A,J)\in\mathcal I}B$ and let
$\mathcal A:T\to X\oplus B$ be its onto aggregate map.
The child-output characters together define a functional $\chi_z$ on $T$.
When $\mathcal A_X(t)=0$, surjectivity of each child shift map realizes
$t$ by a parent shift. The lift condition then gives
$\chi_z(t)=z(\mathcal A_B(t))$.
Thus $\chi_z-z\circ\mathcal A_B$ vanishes on $\ker\mathcal A_X$ and
factors uniquely through the onto map $\mathcal A_X:T\to X$.
Call the resulting functional $\gamma_z$. Uniqueness makes it binary
linear in $z$. Evaluate on a tuple supported on one child to obtain
\eqref{eq:latent-child-character}.
\end{proof}

For a lift on $P_t$, the probability that some $\psi_z$ is nonzero
on $\xi_t$ is its \emph{detection probability}. Let $m_t(S)$ be the
minimum of this probability over all lifts with domain $S$. Such lifts
exist by linear extension from $R_t$ to $P_t$. The minimum is attained
because the spaces are finite.

\begin{lemma}[A lower bound for detection]\label{lem:bellman}
For each $S\le B^*$,
\begin{equation}\label{eq:bellman}
 m_0(S)=1-2^{-\dim S},\qquad
 m_{t+1}(S)\ge\min_g \E_{A,J}\,m_t(S_{AJ}),\qquad
 S_{AJ}=J^*E_A(S,g).
\end{equation}
The minimum is over binary linear $g:S\to F^3$ chosen before the
line and orientation. In particular $\dim S_{AJ}=\dim S-k_A$ is
fixed once $g$ and $A$ are fixed.
\end{lemma}
\begin{proof}
At a leaf the lift is the given family of characters, whose common
kernel has relative size $2^{-\dim S}$. For any parent lift, use the
common extension of Lemma~\ref{lem:latent-common-extension} and its
trace representative $g$. For each child, the map $\phi_{AJ}$ in
\eqref{eq:latent-child-character} has image $S_{AJ}$. Choose a linear
right inverse $\iota:S_{AJ}\to S$ of this map onto its image.
Restricting $\psi_{\iota(z')}$ to that child's input space gives a
lift on $P_t$ with domain $S_{AJ}$. A detection by this lift detects
the noise in the original family whenever that child is selected.
Averaging gives the lower bound in \eqref{eq:bellman}.

\end{proof}

\subsection{A single output map and quotient}

Let $1\le\ell\le b$, let $K=\mathbb F_2^\ell$ and fix any binary
linear surjection $L:B\to K$. At height $s$ set
\[
 V=P_s/\ker(L\lambda_s),\qquad C([u])=LC_s(u),\qquad
 \mu=\operatorname{law}([\xi_s]).
\]
The kernel is taken inside $R_s$. By \eqref{eq:latent-shift-action},
$C$ is well defined and $R_s/\ker(L\lambda_s)$ identifies with $K$
as a subspace of $V$. Consequently
\begin{equation}\label{eq:latent-equivariance}
 C(x+k)=C(x)+k\qquad(x\in V,\ k\in K).
\end{equation}
Uniform input on $P_s$ pushes to uniform input on $V$. Conditional on
a nonzero output difference before applying $L$, the difference is
uniform on $B\setminus\{0\}$ by Lemma~\ref{lem:latent-noise-recursion}.
A fraction $(1-2^{-\ell})/(1-2^{-b})$ of those differences has nonzero
image under $L$. Thus for uniform $x\in V$ and independent $a\sim\mu$,
\begin{equation}\label{eq:true-change}
 \Prob[C(x+a)\ne C(x)]=(1-2^{-\ell})(1-\theta)^s.
\end{equation}

Write $D_s(r)$ for the minimum detection probability over linear
families $G\le V^*$ whose restriction to $K$ has rank $r$.
The same minimum holds for restriction rank at least $r$, since a
larger family can be reduced to rank $r$ without increasing detection.
For $0\le r\le\ell$ we have
\begin{equation}\label{eq:minimum-quotient}
 D_s(r)=\min_{\substack{S_0\le K^*\\ \dim S_0=r}}m_s(L^*S_0).
\end{equation}
Indeed, for $S_0=G|_K$, take a linear section of the restriction
$G\to S_0$ and pull it back along $P_s\to V$. Indexing by $L^*z$
for $z\in S_0$ gives a lift with domain $L^*S_0$, and detection by
this lift implies detection by $G$. Conversely, every such lift vanishes
on $\ker(L\lambda_s)$ and descends to a family on $V$ with restriction
image $S_0$ and unchanged detection probability. This proves both
inequalities.

%% file: source/components/rank_bounds.tex
\section{A sufficient rank for high detection}\label{app:rank}
\label{sec:quantitative-latent}
Set $R=\rho$ from \eqref{eq:quantitative-latent-parameters},
$d=\max\{3R^2+8R,\lceil\ell/3\rceil\}$ and $b=3d$.
Thus $R\le\ell\le b$. Write $q=2^d$ and $\theta=(q^2+q+1)^{-1}$.

\subsection{One orientation per field line}

Call the lists in Appendix~\ref{sec:latent-construction} admissible
up to $R$ if, for every domain $S$ of rank at most $R$ and every
extension $g$, the outgoing domain $S_{AJ}$ is nongeneric with
probability at most $\epsilon_R=2^{-4R}$. The probability averages
over a uniform line and then its orientation. This order matters for
the shorter lists below.

\begin{proposition}\label{prop:balanced-orientations}
Lists containing every isomorphism once are admissible. One can also select a single orientation
$J_A$ for each line so that the lists remain admissible. The same
choices work at every height.
\end{proposition}
\begin{proof}
For fixed $S,g,A$ the image in $U_A^*$ is fixed. A uniform isomorphism
$J:B\to U_A$ carries this image under $J^*$ to a uniform subspace of its
rank, since the general linear group acts transitively. The probability
of a nongeneric subspace is at most $\epsilon_R/2$ by
Lemma~\ref{lem:quantitative-genericity}.

Choose the $J_A$ independently once. For fixed $S,g$, the number $X$
of bad lines is a sum of independent indicators of means at most
$\epsilon_R/2$. With $N_q=q^2+q+1$ we have
\[
 \Prob[X>\epsilon_R N_q]\le
 2^{-\epsilon_R N_q}\E 2^X
 \le \exp[-(\log 2-1/2)\epsilon_R N_q].
\]
There are at most $2^{2bR}$ pairs $S,g$, by listing a binary basis and
its images and padding the lists with zeros. The union bound is below
one, since $\epsilon_R N_q\ge2^{2d-4R}\ge2^d>36dR$
and $\log 2-1/2>1/6$. One may find a successful assignment by finite
enumeration, testing genericity over all extensions. The condition
holds simultaneously, even for a choice of $g$ that uses the entire
list of orientations. No extra randomness is needed at later levels.
\end{proof}

\subsection{Bounding the miss probability}

\begin{proof}[Proof of Theorem~\ref{thm:quantitative-latent}]
Take admissible lists and let $s$ be the least nonnegative integer
with $(1-\theta)^s\le p$. Equation~\eqref{eq:true-change} gives the
required nonlinear error. To track linear detection, put
\[
 h_j=1-\tfrac12(1-3\theta)^j,\qquad B_R=2^R\theta.
\]
For a domain $S$ of rank $r\le R$ write $e(S)=0$ if it is generic
and $e(S)=1$ otherwise. We claim
\[
 1-m_j(S)\le h_j^r+B_R\big(e(S)+j\epsilon_R\big).
\]
This holds at a leaf by \eqref{eq:bellman}, and at rank zero
trivially. For the induction step fix any extension $g$.
By admissibility the expected error term from a child is at most
$B_R(j+1)\epsilon_R$. On a generic parent at most one rank is
lost, with probability at most $3r\theta$. Hence
\[
 \E h_j^{r-k_A}\le h_j^r+3r\theta h_j^{r-1}(1-h_j)
 \le (h_j+3\theta(1-h_j))^r=h_{j+1}^r.
\]
On a nongeneric parent any loss has probability at most $B_R$
by \eqref{eq:latent-arbitrary-loss}, so the same expectation is
at most $h_{j+1}^r+B_R$. Applying \eqref{eq:bellman} proves the claim.

It remains to bound the accumulated error. From the rank test,
$Rp^3\ge1$ since $(1-p^3/2)^R\ge1-Rp^3/2$.
Thus $s\theta\le\ln(1/p)+\theta\le R+1$.
Minimality gives $(1-\theta)^s\ge p(1-\theta)$, including $s=0$.
Since $(1-\theta)^3-(1-3\theta)\le3\theta^2$, telescoping gives
$p^3-(1-3\theta)^s\le3\theta+3s\theta^2$.
Using \eqref{eq:minimum-quotient} and the derivative bound $R$
for the $R$th power on $[0,1]$ gives
\[
 1-D_s(R)\le (1-p^3/2)^R+
 \tfrac32 R(R+2)\theta+2^R\theta+2^R(R+1)\epsilon_R.
\]
Since $\theta\le2^{-8R}$ and
$\tfrac32R(R+2)+2^R\le2^{2R}$ for $R\ge4$, the first two
error terms sum to at most $2^{-6R}$. The last is
$(R+1)2^{-3R}$. This gives $1-D_s(R)\le U_R(p)\le\delta_0/4$.
A higher restriction rank contains a rank-$R$ subfamily.
All choices, including field arithmetic, the lists, the height and
the quotient, use finite searches for rational inputs. The noise
law uses only uniform choices from finite sets.
\end{proof}

%% file: source/components/implementation_appendix.tex
\section{Parameter choices and encoding}\label{app:implementation}

This appendix supplies the implementation details used in
Sections~\ref{vrf:section} and~\ref{sec:completion}. The statements and
the double cover argument remain in the main text.

\subsection{Enumerating the matrix game}\label{app:matrix-encoding}

All auxiliary dimensions and $k$ are fixed before the input formula varies.
If the parity instance has $N_E$ occurrences, there are $N_E^k$
equation tuples. For each tuple, the table, noise, and $l$ choices form a
fixed finite list. Omit zero-probability noise outcomes. The number of
constraint occurrences in $H$ is therefore a fixed constant times $N_E^k$.
Their weights are products of $k$ parity weights, a fixed rational noise
weight, and fixed uniform factors. Such products have polynomial binary
length because $k$ is fixed.

Compute a key by the rank tests, block substitutions, and intercept
corrections above, all in fixed-dimensional binary linear algebra. Normalize
its intercept under the fixed splitting $V=K\oplus W$. The original
occurrence and variable IDs remain in its support. Comparing even every
pair of listed endpoint keys, then numbering the distinct normalized keys,
takes polynomial time. The permutations are translations on a fixed finite
alphabet and can be listed by their full tables. Thus the construction is
an explicit deterministic polynomial-time reduction to the intermediate
weighted game. Its polynomial's degree and constants may depend on the
prescribed final completeness and soundness errors.

\subsection{Disjoint graphs between clouds}\label{app:rounding}

\begin{proof}[Proof of Lemma~\ref{full:rounding}]
We allow weights totaling at most one by adding one null outcome of
the missing weight, worth zero to every labeling. In this extension
we compare the original satisfied weight to the number of satisfied
output edges divided by the number of possible edges before discarding
null outcomes. Orient each unordered pair consistently, inverting
permutations as necessary. There are no loops.

Let $q=2^{d_q}$ be the smallest power of two with
$q\ge\max\{2,(h+1)/\tau\}$. Round the weights $w_e$ to $n_e/q$ by
starting with $n_e=\lfloor qw_e\rfloor$ and distributing the remaining
units to the largest fractional remainders, breaking ties by index.
This changes the weight of any event by at most
$\tfrac12\sum_e|w_e-n_e/q|\le(h+1)/(2q)\le\tau/2$.
Assign the $q$ elements $t\in\F^{d_q}$ to the outcomes in these
multiplicities. A zero-weight null outcome receives no elements.

Let $m$ be the smallest power of two at least $4d_q/\tau^2$. Fix a
nonzero binary linear functional $\phi:\mathbb F_m\to\F$.
Each cloud is $\mathbb F_m\times\F^{d_q}$. For each $t$ assigned to
$e=(u,v,\pi_e)$ join $(x,r)$ at $u$ to $(y,s)$ at $v$ by constraint
$\pi_e$ exactly when
\[
 r+s+\big(\phi(yx^i)\big)_{i=1}^{d_q}=t.
\]
Discard the null outcomes. Each $t$ gives a regular bipartite graph
of degree $m$ with $qm^2$ edges. Different $t$ cannot repeat a pair.
The full normalization is $Q=q^2m^2$, the actual edge count when
the input weights sum to one.

For a fixed $t$, let $B_t$ send a function on the second cloud to
its average on the neighbors of each point of the first. On mean-zero
functions its operator norm for uniform measure is at most
$\sqrt{d_q/m}$. To see this, split into orthogonal frequency spaces
$f(y)(-1)^{z\cdot s}$ for $z\in\F^{d_q}$. Frequency zero gives the
constant average. For $z\ne0$ the output has the same frequency in
$r$, and up to the sign $(-1)^{z\cdot t}$ the operator on $f$ is
\[
 m^{-1}\big((-1)^{\phi(yP_z(x))}\big)_{x,y},
 \qquad P_z(X)=\sum_{i=1}^{d_q} z_i X^i.
\]
Rows corresponding to distinct values of $P_z(x)$ are orthogonal
because multiplication by a nonzero field element is bijective.
Every row has squared Euclidean norm $1/m$ and occurs at most $d_q$
times by the root bound. Hence the largest eigenvalue of the row
Gram matrix is at most $d_q/m$, proving the norm estimate.

For a fixed cloud labeling let $f_b,g_b$ be the indicators of label
$b$ on the first cloud and label $\pi_e(b)$ on the second. The
satisfaction fraction on this graph differs from that for independent
uniform cloud points by at most
\[
 \sum_b\big|\langle f_b,B_tg_b\rangle-\E f_b\,\E g_b\big|
 \le\sqrt{d_q/m}\sum_b\|f_b\|_2\|g_b\|_2
 \le\sqrt{d_q/m}\le\tau/2 .
\]
The last sum is at most one by Cauchy--Schwarz since both families
are partitions. Averaging over $t$ gives the same bound. Choosing a
uniform point independently at each vertex realizes the independent
comparison in expectation since every edge has distinct endpoints.
Conversely a labeling constant on each cloud attains its rounded
weight exactly. Together with rounding this proves the claim.

For fixed $\tau$, $q=O_\tau(h+1)$ and $m=O_\tau(\log(h+2))$.
The field can be constructed by trying binary monic polynomials of
degree $\log_2m$ and testing divisibility by smaller-degree polynomials
up to half that degree. This takes polynomial time in $m$. All
rounding operations on the binary rational weights take polynomial
bit complexity, and the edges can be listed directly.
\end{proof}

\subsection{A quadratic edge bound by disjoint expanding graphs}
\label{app:zigzag}

For fixed tolerance, the following variant removes the factor
$\log^2(h+2)$ from the edge bound. Its dependence on the tolerance
is worse. Weighted-to-unweighted reductions
using mixing graphs go back at least to Crescenzi, Silvestri and
Trevisan~\cite[Theorem~14]{cst}. We use the squaring and zig-zag
construction of Reingold, Vadhan and Wigderson~\cite{rvw}. The point
requiring care here is that different constraints on the same pair
of vertices must use disjoint edge sets.

\begin{proposition}\label{prop:disjoint}
For every rational $0<\eta<1/2$ and integer $q\ge2$, one can
deterministically construct $q$ pairwise edge-disjoint simple regular
bipartite graphs on the same two parts of size $O_\eta(q)$ each.
Each has degree $O_\eta(1)$ and its normalized transition operator
has norm at most $\eta$ on mean-zero functions. The construction
takes polynomial time in $q$, $1/\eta$ and the bit length of $\eta$.
\end{proposition}

\begin{proof}
Let $m$ be the least power of two with $m\ge24/\eta$, $d=m^2$,
and identify the additive group of $P=\mathbb F_{m^8}$ with
$\mathbb F_m^8$. Take the $d$ distinct shifts
\[
 A=\{(x,y,xy,x^2y,\ldots,x^6y):x,y\in\mathbb F_m\}.
\]
Averaging translations by $A$ contracts mean-zero functions by
at most $6/m$. Indeed each nonconstant additive character uses a
nonzero linear form over $\mathbb F_m$ followed by the trace character.
Averaging first over $y$ gives zero unless $x$ is a root of a
polynomial of degree at most six. If that polynomial vanishes
identically, the remaining character in $x$ is nonconstant and
averages to zero. Characters form an orthogonal basis.

Choose $b\in P^\times$ such that all sums in $A+bA$ have unique
representations. A collision forbids a ratio of two nonzero differences.
There are at most $d^2(d-1)^2<d^4-1=|P^\times|$ such ratios.
The same norm estimate holds for $bA$ by conjugation.

Maintain a list of $d^2$ permutations of a set $X$ whose average
operator $M$ has norm at most $\eta$ on mean-zero functions.
Start with a singleton, allowing repetitions. Index all ordered
two-step compositions by $i\in P$ as $\pi_i$, so their average is
$M^2$. The new list on $X\times P$ consists of
\begin{equation}\label{eq:zigzag}
 (x,i)\longmapsto(\pi_{i+a}(x),i+a+bc),
 \qquad (a,c)\in A^2 .
\end{equation}
Each map is a permutation. To bound their average let $J$ average
over the $P$ coordinate. The steps are two shift averages surrounding
the permutation $(x,i)\mapsto(\pi_i(x),i)$. Replacing each shift
average by $J$ changes the operator norm by at most $12/m$ in total
by telescoping, since all operators are contractions. With both
replaced, the operator averages over the second coordinate and
applies $M^2$ to the first. Its norm on mean-zero functions is at
most $\eta^2$. Thus the new norm is at most $\eta^2+12/m\le\eta$.

Stop when $|X|\ge q$ for the first time, so $|X|<q|P|$.
Perform \eqref{eq:zigzag} once more. Number $X$ cyclically, and
for graph $t$, $0\le t<q$, add $t$ to the first output coordinate
modulo $|X|$. This preserves the norm. At a fixed input, the
second output coordinate determines $a,c$ by uniqueness of sums.
The first then determines $t$. This proves simplicity and disjointness.
The final part size is $|X||P|$ and the degree is $d^2$.
Field construction by enumeration, the ratio search and tabulation
of the permutation lists all take polynomial time in $q$, $1/\eta$ and the bit length of $\eta$.
\end{proof}

Apply this proposition with $\eta=\tau/2$ to the $q$ rounded outcomes
in Lemma~\ref{full:rounding}. The same indicator estimate applies
with the new norm. Normalize by $q$ times the number of edges in
one graph, including the potential null outcomes. This gives
$O_\tau(h^2)$ edges, also for the cut application in
Appendix~\ref{app:maxcut}. This order in $q$ is forced if all $q$
outcomes on one pair must have disjoint regular graphs of positive
degree on the same parts. Each vertex needs at least $q$ neighbors,
so each part needs at least $q$ vertices. Other unweighting procedures
need not satisfy this requirement.

\subsection{Exact parameter searches}\label{app:parameters}

The choices of $r_s,p,\tau$ are given in
\eqref{full:eq-repeat-select} and~\eqref{full:eq-budgets}.
We now complete that fixed-error parameter sequence.

The latent construction supplies the threshold $\rho$ at error $p$.
The choices in \eqref{snd:folding-size} are satisfied by
\begin{equation}\label{full:eq-inverse-select}
 r_s=\rho-1,\qquad \alpha=2^{-115r_s^2}(\delta_0/64)^3,\qquad
 \ell=115r_s^2+r_s+3\lceil\log_2(64/\delta_0)\rceil+4.
\end{equation}
Construct the latent data at this $\ell$, and fix $V=K\oplus W$.
All these choices precede the tuple length.

Put
\begin{equation}\label{full:eq-gammas}
 g_0=\frac{\delta_0}{16}2^{-\ell r_s},\qquad
 \gamma_1=\frac{\alpha g_0}{8},\qquad
 \gamma=8\gamma_1=\alpha g_0.
\end{equation}
These are fixed positive rational numbers independent of the labeling and
the parity instance. Write $n=|V|$. Choose a rational $0<b_0\le1$ such that
\begin{equation}\label{full:eq-b0}
 x:=\frac{n-1}{3}b_0^2\le\gamma_1^2.
\end{equation}
For example, take $b_0=\gamma_1/(2n)$. For every integer
$t\ge2$, set $k=t^2$ and $\beta=b_0/t$. The full-table comparison gives
\[
 \operatorname{TV}\le
 \frac12\sqrt{(1+x/t^2)^{t^2}-1}
 \le\frac12\sqrt{e^x-1}\le\gamma_1.
\]
Here $\gamma_1\le1/8$, and $e^x-1\le2x$ for $0\le x\le1$.
Thus the fixed transfer budget works at every such $t$.

Choose the first integer $t_*\ge2$ for which
\begin{equation}\label{full:eq-tuple-select}
 \left(1-\frac{b_0\cdot2^{-\dim W-r_s}}{900t_*}\right)^{t_*^2}<\gamma.
\end{equation}
This is an exact rational test. Its left side is at most
\[
 \exp\left(-\frac{b_0\cdot2^{-\dim W-r_s}}{900}t_*\right),
\]
which tends to zero, so the search terminates.
Set $k=t_*^2$ and $\beta=b_0/t_*$.
Finally choose rational
\begin{equation}\label{full:eq-parity-select}
 0<\xi<\min\left\{\frac1{10},\frac{\varepsilon_0^2}{4k}\right\}.
\end{equation}
Every search is finite and depends only on the prescribed two errors.

\subsection{The final output encoding}\label{app:final-encoding}

By Appendix~\ref{app:matrix-encoding} the weighted game has
$h=O(N_E^k)$ occurrences and a polynomial-length rational description.
The double cover retains these $h$ occurrences. The realization in
Appendix~\ref{app:rounding} uses $O_\tau(h^2\log^2(h+2))$ edges
and polynomially many vertices. The alternative in
Appendix~\ref{app:zigzag} uses $O_\tau(h^2)$ edges. Endpoint identifiers have
$O_\tau(\log(h+2))$ bits after discarding isolated vertices.
Each permutation is a translation on $\F^\ell$ for fixed $\ell$.
The terminating searches for constants are independent of the input
formula. This gives a deterministic polynomial-time reduction.

%% file: source/components/maxcut_appendix.tex
\section{MaxCut composition and graph normalization}\label{app:maxcut}

This consequence uses the established Khot--Kindler--Mossel--O'Donnell
reduction \cite{kkmo}, whose analytic input is the Majority Is Stablest
theorem of Mossel--O'Donnell--Oleszkiewicz \cite{moo}.
Only this section requires these additional inputs.
For a graph with nonnegative rational edge weights, write
$\operatorname{MC}(H)$ for its maximum cut weight. Test probabilities
give weights summing to one. Loops contribute zero and may be deleted
without renormalizing.

\begin{proposition}[KKMO with degree-weighted sampling]\label{mc:kkmo}
Fix a rational $-1<\rho_{\rm cut}<0$ and an error $\zeta>0$. There is a
$\gamma_{\rm cut}>0$, depending only on $\rho_{\rm cut},\zeta$, with the following property.
For every fixed source alphabet, a deterministic polynomial-time map
sends a nonempty unweighted bipartite Unique Games instance $G$ to a rational weighted graph
$H$ such that, with $c=(1-\rho_{\rm cut})/2$ and $s=\arccos(\rho_{\rm cut})/\pi$,
\[
 \operatorname{val}(G)\ge1-\eta
    \ \Longrightarrow\ \operatorname{MC}(H)\ge c(1-2\eta),
 \qquad
 \operatorname{val}(G)\le\gamma_{\rm cut}
    \ \Longrightarrow\ \operatorname{MC}(H)\le s+\zeta.
\]
The total weight, including possible loops, is one.
\end{proposition}

\begin{proof}
Section~8 of \cite{kkmo} assumes regularity on the left. We give the
adaptation for a nonempty bipartite game with uniform sampling of edge
occurrences. Omit isolated vertices. Write $m$ for the number of
occurrences, $L$ for the alphabet size, and $\pi_e$ for the permutation
from left labels to right labels on $e=(v,w)$.

The cut assigns signs $f_w(x)$ to vertices $(w,x)$ with
$x\in\{-1,1\}^L$. Choose a left vertex $v$ with probability
$\deg(v)/m$, then two incident occurrences $e,e'$ independently
and uniformly with replacement. Independently draw uniform $X$ and
form $Y$ by flipping each sign independently with probability $c$.
Put $(P_e x)_{\pi_e(i)}=x_i$. Join $(w,P_e X)$ to $(w',P_{e'}Y)$
with the probability of this outcome as weight, combining repeated
edges. The weights are rational and sum to one. For fixed $L$ and
$\rho_{\rm cut}$ this construction takes polynomial time.

Each sampled occurrence has marginal probability
$(\deg(v)/m)/\deg(v)=1/m$. Given a labeling violating at most an
$\eta$ fraction, use the cut $f_w(x)=x_{\mathrm{label}(w)}$.
With probability at least $1-2\eta$ both occurrences are satisfied.
Conditional on such a pair, the two signs read the same left
coordinate of $X,Y$ and disagree with probability $c$.

Conversely, set $g_v(x)=\E_{e\mid v}f_w(P_ex)$. Here $X,Y$ are coordinatewise $\rho_{\rm cut}$-correlated signs.
Conditional independence of the occurrences given $v,X,Y$ makes the cut weight
\[
 \E_v D_v,\qquad D_v=\tfrac12(1-\E[g_v(X)g_v(Y)]) .
\]
Suppose this exceeds $s+\zeta$. Since $0\le D_v\le1$, the vertices
with $D_v>s+\zeta/2$ have degree-weighted mass greater than
$\zeta/2$, since $\E_v D_v\le s+\zeta/2+\Prob_v[D_v>s+\zeta/2]$.
For each such $v$, $\E[g_v(X)g_v(Y)]<1-2s-\zeta$. Thus Proposition~7.5 of \cite{kkmo},
applied to the $[-1,1]$-valued function $g_v$ with correlation $\rho_{\rm cut}$ and tolerance
$\zeta$, gives a coordinate $i_v$ with
\[
 I_{i_v}(g_v)\ge\nu,\qquad
 I_i(f)=\sum_{S\ni i,\ |S|\le k}\widehat f(S)^2 ,
\]
where $k\ge1$ and $\nu>0$ depend only on $\rho_{\rm cut},\zeta$.
Here the characters are products of signs. No balance assumption
on $g_v$ is needed. Convexity of the square and permutation of
coordinates give
\[
 \nu\le I_{i_v}(g_v)\le\E_{e\mid v}I_{\pi_e(i_v)}(f_w).
\]
Give $v$ the label $i_v$ and label other left vertices arbitrarily.
For each right vertex $w$, choose one label with probabilities
$I_j(f_w)/k$, assigning any leftover probability to a fixed label.
This is possible since $\sum_j I_j(f_w)\le k\|f_w\|_2^2=k$.
For every selected left vertex the expected fraction of incident
constraints satisfied is at least $\nu/k$. Averaging with the same
degree weights gives a labeling of value greater than
$\zeta\nu/(2k)$. Thus $\gamma_{\rm cut}=\min\{1/2,\zeta\nu/(2k)\}$ suffices.
\end{proof}

We include the graph-model conversion to make the simple unweighted
conclusion explicit. For comparison see the conversion
in \cite[Appendix~B]{openai-maxcut}. Here we reuse the same disjoint
graphs as for the Unique Games constraints.

\begin{lemma}[Removing weights]\label{mc:unweight}
For every fixed $\tau>0$, a deterministic polynomial-time algorithm
sends an $N$-vertex rational weighted graph $H$ of total weight at most
one to a simple unweighted graph $J$ and an integer $Q>0$ satisfying
\[
 \left|\frac{\operatorname{MC}(J)}{Q}
                  -\operatorname{MC}(H)\right|<\tau.
\]
\end{lemma}
\begin{proof}
Choose rational $0<\tau'<\min\{\tau,1\}$. Delete all loops without
renormalizing. An edge of MaxCut is a permutation constraint on
two labels requiring one to be the complement of the other.
Apply the construction in Appendix~\ref{app:rounding} with
error $\tau'$ and a null outcome for the missing mass. The clouds
correspond to the original vertices, regardless of how the edges
are oriented. The resulting simple graph has maximum cut size
divided by $Q=q^2m^2$ within $\tau'$ of the original maximum cut
weight. This includes the case of no nonloop edges.
\end{proof}

\subsection{Proof of the hardness consequence}

\begin{proof}[Proof of Corollary~\ref{mc:optimal}]
By continuity choose a rational $\rho_{\rm cut}\in(-1,0)$ such that
$\Delta=\alpha c-s>0$. Choose positive fixed rational
$\eta,\zeta,\tau$ sufficiently small that
\[
 2\alpha c\eta+\zeta+(1+\alpha)\tau<\Delta,
 \qquad \eta<1/2.
\]
Obtain $\gamma_{\rm cut}$ from Proposition~\ref{mc:kkmo}, and apply
Theorem~\ref{full:main} with completeness error $\eta$ and any
positive soundness error below $\min\{\gamma_{\rm cut},1/2\}$.
Compose with Proposition~\ref{mc:kkmo} and Lemma~\ref{mc:unweight}.
The resulting simple graph has normalized optimum at least
$c(1-2\eta)-\tau$ in the satisfiable case and at most
$s+\zeta+\tau$ in the unsatisfiable case. Our error choice gives
\[
 \alpha\bigl(c(1-2\eta)-\tau\bigr)>s+\zeta+\tau.
\]
Thus an $\alpha$-approximation, compared with a fixed rational
threshold between these bounds, would distinguish the two cases.
Every alphabet and error is fixed before the input formula, so the
composition has polynomial running time.
\end{proof}

Goemans and Williamson's semidefinite-programming algorithm achieves
the matching approximation threshold, up to arbitrarily small numerical
error \cite{gw}.
The UGC-to-MaxCut implication and the threshold are due to KKMO.
Theorem~\ref{full:main} supplies their Unique Games premise.
OpenAI also gives a separate direct proof \cite{openai-maxcut}, beginning
from affine 2-to-1 games. Its hidden zero-coordinate decoder shares the
locality principle used here, but its MaxCut theorem is not an input to
the Unique Games proof. See also~\cite[\S8.3]{hadfield-maxcut} for a related local decoding argument in the direct proof.
We assert no converse implication from optimal
MaxCut hardness to Unique Games hardness.

%% file: source/components/comparison.tex
\section{Comparison with the original proof and version 1.0}\label{app:comparison}

All three proofs use OpenAI's latent noise and parity verifier.
The main change in version 1.1 is where the reduction reaches its
target soundness. Write $p$ for the nonlinear error budget and
$\delta_0$ for the target soundness used in the construction.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.20\linewidth}p{.21\linewidth}p{.21\linewidth}p{.29\linewidth}@{}}
\hline
 & OpenAI~\cite{openai} & \href{https://github.com/stuartah/research-notes/tree/f342248c79890a13af80679d3ae80cac5eceeb04/ugc}{Version 1.0} & Version 1.1\\
\hline
Detection guarantee & $1/8$ & $2/15$ & $1-\delta_0/4$\\
Sufficient rank & $r_*(p)$ in Lemma 3.1 & $O(p^{-6})$ & $O(p^{-3}\log(1/\delta_0))$\\
Expansion input & Khot--Minzer--Safra & Ellis--Kindler--Lifshitz & Ellis--Kindler--Lifshitz\\
Removing weights & Rounding and subdivision & Rounding and subdivision & Disjoint graphs between vertex copies\\
Final game & Repeat & Repeat & No further repetition\\
\hline
\end{tabular}
\end{center}

\paragraph{Detection.}
The first two rows compare sufficient bounds at different detection
levels. OpenAI's Lemma~3.1 gives the guarantee for sufficiently large
output dimension. Version 1.0 uses an enlargement step. Following
Elboim~\cite{elboim} and R17~\cite{r17}, we choose the block dimension
directly. R17 proves a cubic sufficient rank at detection $1/8$.
Its discussion of the limits of the method also anticipates detection
near $1-\exp(-Rp^3/2)$ for an idealized process starting at rank $R$
and losing one rank with probability $3r\theta$ at rank $r$.
For the actual construction, Appendix~\ref{app:rank} bounds the miss
probability by $(1-p^3/2)^R+(R+2)2^{-3R}$, including the error from
nongeneric spaces. This finite bound lets us choose $R$ for each
target soundness before constructing the game.

\paragraph{Decoding.}
OpenAI derives Theorem~5.1 of~\cite{openai} from Grassmann expansion.
Both versions of this note use the level inequality of
Ellis--Kindler--Lifshitz~\cite{ekl}. In version 1.1, acceptance at least
$\delta_0/2$ forces low-rank mass at least $\delta_0/4$
(Lemma~\ref{snd:spectral}). The covering argument builds on
Elboim's Lemma~3. Lemmas~\ref{snd:transfer} and~\ref{snd:fourier-decode}
show how to obtain agreement using only the information available
at each endpoint.

\paragraph{Why the final repetition disappears.}
In Section~7 of~\cite{openai} and in version 1.0, a violated constraint
can still satisfy three edges of its four-edge path. Repetition then
reduces the soundness of the resulting game. Here the matrix game
already has soundness at most $\delta_0/2$. The bipartite double cover
preserves its value, and Lemma~\ref{full:rounding} changes it by at most
$\tau\le\delta_0/2$. This preserves the alphabet and gives the
$O(\varepsilon^{-6}\log^2(1/\delta))$ bits per label in
Theorem~\ref{full:main}. Repetition on the underlying parity questions
remains part of the proof.

%% file: main.bbl
\begin{thebibliography}{10}

\bibitem{openai}
{OpenAI}.
\newblock The {Unique Games} theorem, 2026.
\newblock Manuscript dated 23 September 2026. Numbered statements refer to the
  \href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/The-Unique-Games-Theorem-September-23-2026/paper.pdf}{58-page
  public version released 6 October 2026}. Repository:
  \url{https://github.com/openai/math}. Commit:
  \texttt{adc7f124\allowbreak{}1b42e322\allowbreak{}a6451854\allowbreak{}ab7e4b4c\allowbreak{}146bf78a}.
  PDF SHA-256:
  \texttt{04d0290a\allowbreak{}9cb7ee81\allowbreak{}5060f82c\allowbreak{}f556cee8\allowbreak{}93d32b52\allowbreak{}55613160\allowbreak{}ca8b8d02\allowbreak{}a5fe1289}.

\bibitem{r17}
{acprk}.
\newblock A remark on the rank threshold of the latent alphabet gadget in
  \emph{The {Unique Games} Theorem}.
\newblock
  \href{https://github.com/acprk/openai-math-remarks/tree/5d85bdd9e13f4ba837e72f295f78a9300c9e835b/remarks/R17-latent-gadget-threshold}{Remark
  R17, \texttt{openai-math-remarks}}, 2026.
\newblock Repository identifier used for attribution. See the
  \href{https://github.com/acprk/openai-math-remarks/blob/5d85bdd9e13f4ba837e72f295f78a9300c9e835b/remarks/R17-latent-gadget-threshold/note.tex}{mathematical
  note}, accessed 21 December 2026.

\bibitem{khotsurvey}
Subhash Khot.
\newblock On the {Unique Games Conjecture} (invited survey).
\newblock In {\em 2010 IEEE 25th Annual Conference on Computational
  Complexity}, pages 99--121, 2010.
\newblock \href{https://doi.org/10.1109/CCC.2010.19}{doi:10.1109/CCC.2010.19}.
  \href{https://cs.nyu.edu/~khot/papers/UGCSurvey.pdf}{Author manuscript}.

\bibitem{raghavendra}
Prasad Raghavendra.
\newblock Optimal algorithms and inapproximability results for every {CSP}?
\newblock In {\em Proceedings of the Fortieth Annual ACM Symposium on Theory of
  Computing}, pages 245--254, 2008.
\newblock
  \href{https://doi.org/10.1145/1374376.1374414}{doi:10.1145/1374376.1374414}.
  \href{https://people.eecs.berkeley.edu/~prasad/Files/extabstract.pdf}{Author
  manuscript}.

\bibitem{kkmo}
Subhash Khot, Guy Kindler, Elchanan Mossel, and Ryan O'Donnell.
\newblock Optimal inapproximability results for {MAX-CUT} and other 2-variable
  {CSPs}?
\newblock {\em SIAM Journal on Computing}, 37(1):319--357, 2007.
\newblock
  \href{https://doi.org/10.1137/S0097539705447372}{doi:10.1137/S0097539705447372}.
  Numbered statements refer to the
  \href{https://www.stat.berkeley.edu/~mossel/publications/max_cut_final.pdf}{author
  manuscript dated 7 February 2007}.

\bibitem{openai-release}
{OpenAI}.
\newblock Mathematical manuscripts and proof artifacts: repository status.
\newblock
  \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/README.md}{README,
  revision d8a83e9}, 2026.
\newblock Accessed 15 December 2026.

\bibitem{community-ugc}
{oai-math-revised contributors}.
\newblock The {Unique Games} theorem: community revision and verification
  record.
\newblock
  \href{https://mathcommunity.github.io/oai-math-revised/papers/The-Unique-Games-Theorem-September-23-2026/}{mathcommunity.github.io/oai-math-revised},
  2026.
\newblock Lean verification section, accessed 21 December 2026.

\bibitem{khot}
Subhash Khot.
\newblock On the power of unique 2-prover 1-round games.
\newblock In {\em STOC 2002}, pages 767--775, 2002.
\newblock
  \href{https://doi.org/10.1145/509907.510017}{doi:10.1145/509907.510017}.

\bibitem{moshkovitz}
Dana Moshkovitz.
\newblock On the proof of the {Unique Games Conjecture}.
\newblock Technical Report TR26-353, Electronic Colloquium on Computational
  Complexity, 2026.
\newblock Manuscript dated 28 November 2026; posted 29 November 2026.
  \href{https://eccc.weizmann.ac.il/report/2026/353/}{ECCC record}.

\bibitem{fortnow-claude}
{Claude (Anthropic), for Lance Fortnow}.
\newblock The {Unique Games} theorem: An expository account of the proof, 2026.
\newblock 7 October 2026. AI-generated expository rewrite prepared for Lance
  Fortnow; accessed 15 December 2026.
  \href{https://github.com/fortnow/AI-Papers/blob/50ed034c9c1a9be7b08d3722eaa213108621b757/unique-games-theorem-expository.pdf}{Manuscript
  and source repository}.

\bibitem{elboim}
Ariel Elboim.
\newblock The {Unique Games} theorem: A short self-contained proof, 2026.
\newblock Version 1.0, 9 October 2026;
  \href{https://github.com/lgboim/unique-games-short-proof/blob/5804efc42d4a4921baf221bd55730223b6af4ad1/papers/ugc_short_proof.pdf}{11-page
  short proof}.
  \href{https://doi.org/10.5281/zenodo.23265572}{doi:10.5281/zenodo.23265572}.

\bibitem{dkkms}
Irit Dinur, Subhash Khot, Guy Kindler, Dor Minzer, and Muli Safra.
\newblock Towards a proof of the {2-to-1} games conjecture?
\newblock {\em Theory of Computing}, 21(11):1--50, 2025.
\newblock
  \href{https://doi.org/10.4086/toc.2025.v021a011}{doi:10.4086/toc.2025.v021a011}.

\bibitem{ks}
Subhash Khot and Muli Safra.
\newblock A two-prover one-round game with strong soundness.
\newblock {\em Theory of Computing}, 9(28):863--887, 2013.
\newblock
  \href{https://theoryofcomputing.org/articles/v009a028/}{doi:10.4086/toc.2013.v009a028}.

\bibitem{kmsadvice}
Subhash Khot, Dor Minzer, and Muli Safra.
\newblock On independent sets, 2-to-2 games and {Grassmann} graphs.
\newblock {\em Theory of Computing}, 21(10):1--55, 2025.
\newblock STOC 2017, 576--589;
  \href{https://theoryofcomputing.org/articles/v021a010/}{doi:10.4086/toc.2025.v021a010}.

\bibitem{bks}
Boaz Barak, Pravesh~K. Kothari, and David Steurer.
\newblock Small-set expansion in {Shortcode} graph and the {2-to-2} conjecture.
\newblock In Avrim Blum, editor, {\em 10th Innovations in Theoretical Computer
  Science Conference (ITCS 2019)}, volume 124 of {\em Leibniz International
  Proceedings in Informatics (LIPIcs)}, pages 9:1--9:12. Schloss
  Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik, 2019.
\newblock
  \href{https://doi.org/10.4230/LIPIcs.ITCS.2019.9}{doi:10.4230/LIPIcs.ITCS.2019.9}.
  Numbered statements refer to
  \href{https://arxiv.org/abs/1804.08662v1}{arXiv:1804.08662v1, 23 April 2018}.

\bibitem{hastad}
Johan H{\aa}stad.
\newblock Some optimal inapproximability results.
\newblock {\em Journal of the ACM}, 48(4):798--859, 2001.
\newblock
  \href{https://doi.org/10.1145/502090.502098}{doi:10.1145/502090.502098}.
  Numbered statements refer to the
  \href{https://people.kth.se/~johanh/optimalinap.pdf}{author manuscript dated
  18 February 2002}.

\bibitem{ekl}
David Ellis, Guy Kindler, and Noam Lifshitz.
\newblock An analogue of {Bonami}'s lemma for functions on spaces of linear
  maps, and 2-2 games, 2026.
\newblock \href{https://arxiv.org/abs/2209.04243v2}{arXiv:2209.04243v2}, 22
  January 2026. Numbered statements and quantitative constants refer to this
  version. Earlier version in \emph{STOC 2023}, pp.~656--660,
  \href{https://doi.org/10.1145/3564246.3585116}{doi:10.1145/3564246.3585116}.

\bibitem{kms}
Subhash Khot, Dor Minzer, and Muli Safra.
\newblock Pseudorandom sets in {Grassmann} graph have near-perfect expansion.
\newblock {\em Annals of Mathematics}, 198(1):1--92, 2023.
\newblock
  \href{https://doi.org/10.4007/annals.2023.198.1.1}{doi:10.4007/annals.2023.198.1.1}.
  Numbered statements refer to
  \href{https://eccc.weizmann.ac.il/report/2018/006/revision/2/download}{ECCC
  TR18-006, revision 2, 19 May 2018}.

\bibitem{ds}
Irit Dinur and David Steurer.
\newblock Analytical approach to parallel repetition.
\newblock In {\em STOC 2014}, pages 624--633, 2014.
\newblock
  \href{https://doi.org/10.1145/2591796.2591884}{doi:10.1145/2591796.2591884}.
  Numbered statements refer to the
  \href{https://www.dsteurer.org/paper/productgames.pdf}{author manuscript
  dated 10 June 2014}.

\bibitem{bgs}
Mihir Bellare, Oded Goldreich, and Madhu Sudan.
\newblock Free bits, {PCP}s, and nonapproximability---towards tight results.
\newblock {\em SIAM Journal on Computing}, 27(3):804--915, 1998.
\newblock
  \href{https://doi.org/10.1137/S0097539796302531}{doi:10.1137/S0097539796302531}.

\bibitem{moo}
Elchanan Mossel, Ryan O'Donnell, and Krzysztof Oleszkiewicz.
\newblock Noise stability of functions with low influences: invariance and
  optimality.
\newblock {\em Annals of Mathematics}, 171(1):295--341, 2010.
\newblock
  \href{https://doi.org/10.4007/annals.2010.171.295}{doi:10.4007/annals.2010.171.295}.

\bibitem{gw}
Michel~X. Goemans and David~P. Williamson.
\newblock Improved approximation algorithms for maximum cut and satisfiability
  problems using semidefinite programming.
\newblock {\em Journal of the ACM}, 42(6):1115--1145, 1995.
\newblock
  \href{https://doi.org/10.1145/227683.227684}{doi:10.1145/227683.227684}.

\bibitem{openai-maxcut}
{OpenAI}.
\newblock A direct proof of optimal {Max-Cut} hardness, 2026.
\newblock Manuscript dated 23 September 2026. Numbered statements refer to the
  \href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/A-Direct-Proof-of-Optimal-Max-Cut-Hardness-September-23-2026/paper.pdf}{38-page
  public version released 6 October 2026}. Repository:
  \url{https://github.com/openai/math}. Commit:
  \texttt{adc7f124\allowbreak{}1b42e322\allowbreak{}a6451854\allowbreak{}ab7e4b4c\allowbreak{}146bf78a}.
  PDF SHA-256:
  \texttt{32a11e79\allowbreak{}3f6e379c\allowbreak{}8d750f8f\allowbreak{}3560a6b0\allowbreak{}648bee56\allowbreak{}441efd25\allowbreak{}bceea9c2\allowbreak{}b7ffb849}.

\bibitem{cst}
Pierluigi Crescenzi, Riccardo Silvestri, and Luca Trevisan.
\newblock On weighted vs.\ unweighted versions of combinatorial optimization
  problems.
\newblock {\em Information and Computation}, 167:10--26, 2001.
\newblock \href{https://lucatrevisan.github.io/pubs/cst-full.pdf}{Author
  version}, Theorem~14.

\bibitem{rvw}
Omer Reingold, Salil Vadhan, and Avi Wigderson.
\newblock Entropy waves, the zig-zag graph product, and new constant-degree
  expanders.
\newblock {\em Annals of Mathematics}, 155:157--187, 2002.
\newblock \href{https://arxiv.org/abs/math/0406038}{arXiv:math/0406038}.

\bibitem{hadfield-maxcut}
Stuart Hadfield.
\newblock {On the proof of optimal hardness of approximation for MaxCut}.
\newblock \href{https://hexagonmath.org/2612.03595v1}{Hexagon:2612.03595v1},
  2026.

\end{thebibliography}
